\documentclass[11pt,reqno,letterpaper]{amsart}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{longtable}
\usepackage{xcolor}
\definecolor{paperlink}{RGB}{0,0,114}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=paperlink,citecolor=paperlink,urlcolor=paperlink,
  pdftitle={A counterexample to Bellissard's gap labelling conjecture}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}

\renewcommand{\O}{\mathcal{O}}
\newcommand{\Lam}{\Lambda}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\inner}[2]{\langle #1,#2\rangle}
\newcommand{\lean}[1]{\texttt{#1}}
\newcommand{\runin}[1]{\textbf{#1}}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rep}{\operatorname{rep}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Cross}{C(X)\rtimes\Z^n}
\newcommand{\tm}{\tau_\mu}
\newcommand{\range}{\tau_\mu(K_0(C(X)\rtimes\Z^n))}
\newcommand{\freq}{\mu(C(X,\Z))}
\newcommand{\eps}{\varepsilon}
\begin{document}

\title[A counterexample to the gap labelling conjecture]{A counterexample to Bellissard's gap labelling conjecture}

\author[]{Brandon Barker}
\urladdr{https://brandonbarker.me/proofs/}

\subjclass[2020]{Primary 46L80; Secondary 19K14, 46L55, 52C23, 37B10}
\keywords{Gap labelling, crossed products, Cantor minimal systems, measured index, formal verification}

\begin{abstract}
Let $\mathbb{Z}^n$ act freely and minimally by homeomorphisms on a Cantor set $X$, and let $\mu$ be an invariant probability measure on $X$. Bellissard's gap labelling conjecture asserts that the image of the induced trace on $K_0(C(X)\rtimes\mathbb{Z}^n)$ equals the group $\mu(C(X,\mathbb{Z}))$ of integrals of continuous integer-valued functions on $X$. We prove that for some $n\ge 1$, some such action and some such measure the first group properly contains the second. The example has $n=10$. It is obtained by cutting the plane along nine families of parallel lines attached to the lattice $\mathcal{O}^2$, where $\mathcal{O}=\mathbb{Z}[s,\sqrt2]$ and $s^3=s+1$, and dividing by a subgroup of rank two. An integer-valued functional controls the areas of regions bounded by these lines. Through a cobordism calculus we find an equivariant family of combinatorial surfaces whose integrated Euler characteristic $\chi$ has odd value under this functional. Half of $\chi$ is the measured index of a de Rham--Dirac operator restricted to an eigenspace of the rotation of one-forms, and so lies in the range of the trace, but it does not lie in $\mu(C(X,\mathbb{Z}))$. The results and their proofs are formalized in Lean~4, with the crossed product realized in its regular representation and the range of the trace encoded as the group generated by the traces of projections. The agreement of these encodings with the usual definitions lies outside the formal proof.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}

Let the group $\Z^n$ act freely and minimally by homeomorphisms on a Cantor set $X$, and let $\mu$ be an invariant Borel probability measure on $X$. The measure induces a tracial state $\tm$ on the crossed product C*-algebra $\Cross$, and hence a homomorphism from $K_0(\Cross)$ to $\R$. Following Kaminker and Putnam~\cite[Section~1]{KP}, we write $\range$ for its image. If $U\subseteq X$ is clopen, the characteristic function of $U$ is a projection of trace $\mu(U)$. Consequently $\range$ contains the group
\begin{equation*}
\freq=\Bigl\{\int_X f\,d\mu : f\in C(X,\Z)\Bigr\}
\end{equation*}
generated by the measures of clopen sets~\cite[Section~1 and Proposition~2.5]{KP}. Bellissard's \emph{gap labelling conjecture}, in the form stated in~\cite[Conjecture~1.1]{KP}, asserts that the two groups are equal:
\begin{equation*}
\range=\freq.
\end{equation*}

The conjecture arose in the mathematical physics of aperiodic solids. The observables of such a solid lie in a C*-algebra of this kind, and the value of the integrated density of states of a Hamiltonian in a gap of its spectrum is the trace of a spectral projection. The range of the trace on $K_0$ therefore contains all possible labels of gaps. This approach goes back to Bellissard~\cite{B86,B92}. Liu, Rosenberg and Trevi\~no~\cite[Sections~1 and~2.4]{LRT} cite~\cite{B86}, which we know only through such accounts, as the source of the conjecture, while Benameur and Mathai~\cite[Section~1]{BM} date it to the late 1980s and cite~\cite{B92}. In~\cite[Theorem~19]{B92} Bellissard recalls a formula of Connes for free smooth actions of $\R^n$ on manifolds, and at the end of~\cite[Section~6.1]{B92} he conjectures that related formulae remain valid when the underlying space is merely compact. Bellissard, Herrmann and Zarrouati asked to ``prove or disprove'' the corresponding equality for hulls of point sets with totally disconnected canonical transversal~\cite[Problem~1.15]{BHZ}, and this is the source cited in~\cite{KP}. The formulation for actions of $\Z^n$ on Cantor sets appears in~\cite[Section~1]{BKL}, \cite[Conjecture~1]{BOO}, \cite[Conjecture~1.1]{BOO02}, \cite[Conjecture~1.1]{KP} and~\cite[Section~1.2]{M}.

\subsection{History}

Bellissard proved the equality for $n=1$~\cite[Theorem~15]{B92}. Van Elst proved it for a class of actions of $\Z^2$~\cite{vE}, as reported in~\cite[Theorem~1.16 and Section~6.3, Theorem~6.13]{BHZ}, and Bellissard, Kellendonk and Legrand proved it for $n\le3$~\cite[Theorem~2 and the remark following it]{BKL}.

From 2001 on, three groups independently proposed proofs in every dimension: Benameur and Oyono-Oyono~\cite{BOO,BOO02}, \cite[Theorem~10]{BOO07}, Kaminker and Putnam~\cite[Theorem~4.3]{KP}, and Bellissard, Benedetti and Gambaudo~\cite[Theorem~1.16 and Section~6]{BBG}. According to~\cite[Section~1]{KP}, all three rest on index theory for foliated spaces, namely the measured index theorem of Connes~\cite[Section~4, Theorem~2]{Co} in the form given by Moore and Schochet~\cite{MS}, which we cite after~\cite[Proposition~2.4]{KP} and~\cite[Theorem~7]{BOO07}. Through this theorem the range of the trace becomes the range of the Ruelle--Sullivan current of $\mu$ on the top-degree component of the Chern character of the mapping torus $(X\times\R^n)/\Z^n$; see~\cite[Propositions~2.1--2.4, 3.1 and~3.2]{KP}, \cite[Theorem~7]{BOO07} and~\cite[Theorems~9.1 and~9.2]{ADRS}. The statement was afterwards used as a theorem, for instance in the proof of~\cite[Proposition~3.7]{M16}. It is also the case of vanishing field in the magnetic gap labelling conjecture of Benameur and Mathai~\cite[Section~1 and Conjecture~1]{BM}.

The last step of these arguments requires that the top component of the Chern character take values in integral cohomology. In~\cite[Proposition~7]{BOO07} this step relies on a claimed homogeneity of the image of the Chern character due to Forrest and Hunton~\cite{FH}, which we know only as quoted in~\cite[Theorem~9]{BOO07}, and the authors record that ``the referee of the present paper pointed out that there might be a mistake in the proof of this homogeneity''~\cite[Introduction]{BOO07}. G\"ahler, Hunton and Kellendonk observed that torsion in integral cohomology may cause problems for some of the arguments~\cite[Section~1]{GHK}; compare~\cite[Section~1.2]{M}. Akkermans, Don, Rosenberg and Schochet explained that the Chern character need not be integral above dimension three~\cite[Remark~9.4]{ADRS}, that its integrality ``is used in all of the proofs''~\cite[Remark~9.7]{ADRS}, and that the two groups agree at least up to the factor $\lceil n/2\rceil!$~\cite[Remark~9.6]{ADRS}. The general case has since been treated as open~\cite[Section~3.3]{Kel}, \cite[Remark~4.3]{MM}. In July 2026 Matui wrote that ``the general integral problem should not be regarded as completely settled''~\cite[Section~1.2]{M}, and in December 2026 Shmalo listed a question on pairings of codegree at least four, adding that in the case $J=\emptyset$ ``this is the question of gap labelling in dimension at least four''~\cite[Section~8, Problem~1]{Sh}.

Several authors looked for a counterexample along this route. Liu, Rosenberg and Trevi\~no found a four-dimensional substitution tiling whose Chern character is not integral~\cite[Section~4.1]{LRT}. The failure there comes from torsion, which the Ruelle--Sullivan current does not detect~\cite[Section~4.2]{LRT}. They also gave counterexamples to an equivariant variant of the conjecture~\cite[Theorem~2.1 and Section~4.3]{LRT} and for rotational tiling spaces~\cite[Corollary~2.1]{LRT}, neither of which concerns free actions of $\Z^n$. Of the original conjecture they wrote: ``Unfortunately we are not able with the present techniques to produce a counterexample to the gap-labeling conjecture in high dimensions, though we would not be surprised if such a counterexample exists''~\cite[Section~1]{LRT}. Finding one through a non-cubical substitution, they added, ``seems out of reach at the moment''~\cite[Section~4.2]{LRT}. Drawing on Rosenberg's note on the $K$-theory of 4-complexes~\cite[Section~1 and Theorem~1]{R}, they linked non-integrality in dimension four to cup squares of classes in $H^2$ that are not divisible by two~\cite[Section~4]{LRT}. Matui proved gap labelling up to a factor of two for free actions of $\Z^4$ and $\Z^5$ and formulated a version for ample groupoids~\cite[Sections~1.2 and~1.3]{M}; see also~\cite[Remark~3.8]{M16}. For ample groupoids with torsion-free stabilizers that satisfy the rational Baum--Connes conjecture, Proietti and Yamashita~\cite[Theorem~B]{PY} identify the rationalized $K$-groups of the groupoid C*-algebra with rational groupoid homology. An older counterexample of Bellissard and Scoppola~\cite{BS}, which we know only as recalled in~\cite[Appendix~B]{BM}, concerns a different statement about the Fourier frequency module of an almost periodic potential.

\subsection{Main result}

\begin{theorem}\label{thm:main}
There exist an integer $n\ge1$, a Cantor set $X$, a free and minimal action of $\Z^n$ on $X$ by homeomorphisms, and an invariant Borel probability measure $\mu$ on $X$ such that
\begin{equation*}
\freq\subsetneq\range.
\end{equation*}
\end{theorem}

Here a Cantor set is a nonempty compact metrizable totally disconnected space without isolated points, an action is free if no nonzero group element fixes a point, and it is minimal if every orbit is dense. The example constructed in the proof has $n=10$. In the formal statement the crossed product is realized in its regular representation on $L^2(X,\mu)\otimes\ell^2(\Z^n)$, as in~\cite[Section~3.1]{BM}, and $\range$ is encoded as the group generated by the traces of projections in matrix algebras over it; compare~\cite[Section~1.1]{BOO07}. Appendix~\ref{app:lean} discusses these encodings.

With the crossed product and the range of the trace understood in this way, the theorem negates~\cite[Conjecture~1.1]{KP}. Its hypotheses are those of that statement and imply the weaker ones of~\cite[Conjecture~1.1]{BOO02}, \cite[Theorem~10]{BOO07} and~\cite[Section~1.2]{M}. None of these statements requires unique ergodicity. Ergodic measures occur in the low-dimensional theorems~\cite[Theorem~15]{B92} and~\cite[Theorem~1.16]{BHZ}, in the motivation of~\cite[Introduction]{BOO07}, and in the abstract and Theorem~1.1(5) of the published version of~\cite{BBG}, whose proof in Section~6.2 starts from an arbitrary invariant probability measure. Bellissard, Kellendonk and Legrand describe the invariant measure as ``le plus souvent ergodique''~\cite[abridged French version]{BKL}, and Bellissard, Herrmann and Zarrouati introduce their problem for ``any invariant probability measure''~\cite[Section~1.5]{BHZ}. We make no claim about ergodicity of the measure in our example or about its uniqueness.

The formulations in~\cite[Problem~1.15]{BHZ} and~\cite[Theorem~1.16]{BBG} concern hulls of point sets and tilings. The literature connects these with the Cantor form~\cite[Section~3.4 and Theorem~6.1]{BHZ}, \cite[Section~5]{KP}, \cite[Remark~9.7]{ADRS}. Theorem~\ref{thm:main} is in the Cantor form. The construction of our system resembles the description of cut-and-project hulls in~\cite[Section~3.4]{BHZ}, but we do not identify it with the hull of a point set.

\subsection{Outline of the proof}

\runin{The system (Section~\ref{sec:system}).} Let $\O=\Z[s,\sqrt2]$ with $s^3=s+1$, a real order of rank six, and let $\Lam=\O^2\cong\Z^{12}$, embedded densely in the plane. The plane carries nine families of parallel lines. Translation by $\Lam$ permutes the lines of each family, and the offsets of the families are chosen so that no three lines meet. Cutting the plane along all these lines and dividing by a subgroup of $\Lam$ of rank two gives a Cantor set $X$ on which a complementary subgroup $G\cong\Z^{10}$ acts. The measure $\mu$ comes from Lebesgue measure, and $\freq$ is contained in the group $\Gamma$ generated by the integrals of compactly supported integer-valued functions that are constant on the cells cut out by finitely many of the lines.

\runin{A functional on areas (Section~\ref{sec:area}).} We write such areas as combinations of contributions from the crossings of pairs of lines, with coefficients forming an integer flow. An explicit functional $\varphi$ with integer values on a group $\Delta\supseteq\Gamma$ then agrees, on determinants of pairs of vectors in $\Lam$, with an odd multiple of an alternating form $u_0\colon\Lam\times\Lam\to\Z$. If $\varphi(\chi)$ is odd, then $\chi/2\notin\Gamma$.

\runin{A family of surfaces (Sections~\ref{sec:cob} and~\ref{sec:alg}).} We look for an equivariant family $S$ of closed oriented combinatorial surfaces, parametrized by points of the plane, whose integrated Euler characteristic $\chi(S)$ lies in $\Delta$ and has $\varphi(\chi(S))$ odd. Rather than write $S$ down, we introduce a cobordism group $Q$ generated by systems of paths, with relations coming from triangulated pieces bounded by such systems. The group $Q$ has a distinguished element $\eps$ of order at most two, and $\eps=0$ means that a suitable $S$ exists. Three elementary pieces, a pair of pants, a ladder and an exchange strip, give enough relations to expand classes attached to seven of the nine families in a basis adapted to the other two. In a fixed integer combination of $126$ such expansions all classes cancel and the coefficient of $\eps$ is odd.

\runin{Half the Euler characteristic is a trace (Sections~\ref{sec:index}--\ref{sec:proof}).} Theorem~\ref{thm:half} states that $\chi(S)/2\in\range$ for every such family $S$. We cover each surface by a mesh of squares and build a de Rham complex of Sobolev spaces on it. A \v{C}ech--de Rham double complex shows that this complex is homotopy equivalent to a complex of finite type whose alternating trace is $\chi(S)$. The folded operator therefore has measured index $\chi(S)$. It intertwines the rotation of one-forms with a rotation on two copies of the functions, and its restriction to one eigenspace has index $\chi(S)/2$. The measured index of a Fredholm operator over the crossed product lies in the range of the trace, which completes the proof.

Two steps rest on finite computations in exact integer arithmetic: the arithmetic conditions on pairs of families in Lemma~\ref{lem:cert}, and the cancellation in Proposition~\ref{prop:vanish} for the weights listed in Appendix~\ref{app:weights}. Both are checked by the Lean kernel, and a short script that repeats them accompanies this paper.

\subsection{What was known and what is new}

Several ingredients are classical. The inclusion $\freq\subseteq\range$ is~\cite[Proposition~2.5]{KP}. The reduction of the range of the trace to values of the Ruelle--Sullivan current on the Chern character~\cite{BOO,KP,BBG,ADRS}, through the measured index theorem~\cite{Co,MS}, guided the search for the example. So did the link between a non-integral Chern character and cup squares~\cite{R}, \cite[Section~4]{LRT}, the integrality properties of the Chern character going back to Adams~\cite{A}, which we know from later accounts such as~\cite[Introduction]{Hau} and~\cite[Lemma~4.1]{HHZ}, and the expectation that a counterexample might exist~\cite[Section~1]{LRT}.

Hulls of cut-and-project patterns are described as cut tori in~\cite[Section~3.4, Theorem~3.8]{BHZ}. Forrest, Hunton and Kellendonk identified them with mapping tori of minimal Cantor $\Z^d$-systems~\cite[Corollary~I.10.10]{FHK} and computed their cohomology from the module generated by indicator functions of polytopes bounded by singular hyperplanes~\cite[Chapters~IV and~V]{FHK}. G\"ahler, Hunton and Kellendonk extended this to the integral cohomology of almost canonical schemes~\cite[Definition~2.7 and Section~3.1]{GHK}. Kalugin identified the cohomology ring of the hull of a quasiperiodic pattern with that of the complement in a torus of an arrangement of thickened affine tori~\cite[Section~3]{K}.

On the analytic side, the fact that the measured index of a Fredholm operator over the crossed product is a value of the trace on $K_0$ is standard; compare~\cite[Section~1.2]{BOO07} and~\cite[Section~3.3]{BM}. We use the idempotent associated with a parametrix that Piazza and Schick call the Connes--Skandalis projector~\cite[Section~2.1, (2.4)]{PS}. A related idempotent appears in the work of Connes and Moscovici~\cite{CM}, which we know through~\cite[Section~2.1]{PS} and~\cite[Section~3.3]{BM}. That the Euler characteristic of a measured foliation is computed by its leafwise de Rham complex is due to Connes~\cite[Section~3, Theorem~1]{Co}.

To our knowledge the following are new: a counterexample to the conjecture for a free minimal action of $\Z^n$ on a Cantor set; the arithmetic design over $\Z[s,\sqrt2]$, with nine directions of lines and offsets chosen so that no three lines meet, which keeps half of a certain number out of $\freq$ while admitting that half as a trace value; and the cobordism calculus of equivariant surface families together with the direct computation of the halved measured index of their de Rham complex.

The example was first found by an informal argument through the Chern character and a Steenrod square on the mapping torus, recorded in the documentation of~\cite{Repo}. We do not rely on that argument. The proof given here follows the route of the Lean formalization, which assumes nothing from the literature. Remark~\ref{rem:cohom} describes the connection between the two.

\subsection{Limits}

We give a single example, in dimension ten, and make no claim about ergodicity of its measure. The cases $4\le n\le9$ remain open. The theorem for $n\le3$ and the bounds up to denominators, such as~\cite[Remark~9.6]{ADRS} and~\cite[Section~1.3]{M}, are unaffected. The witness is a value of the trace, and we do not realize it as a spectral projection of an explicit Hamiltonian or other operator. The offsets of the lines are powers of one real number chosen to avoid countably many algebraic relations, and the surface family is obtained by an existence argument. The agreement of the formal encodings of the crossed product and of the range of the trace with their usual definitions rests on the literature cited in Appendix~\ref{app:lean}.

\subsection{Formalization}

Theorem~\ref{thm:main}, all other numbered results and their proofs have been formalized in Lean~4 with Mathlib~\cite{Repo}. The development has about 32,000 lines. This paper gives the ideas and the nonstandard arguments in full and summarizes routine verifications, pointing to the files that contain them. Appendix~\ref{app:lean} matches the statements with the Lean declarations and explains how the crossed product, its trace and the range of the trace on $K_0$ are encoded, and records that the agreement of these encodings with the usual definitions lies outside the formal proof. The result, the formalization and this text were produced by AI systems, as described in the statement on the use of AI before the references.

For works listed with an arXiv version, section, theorem and equation numbers refer to that version, except where the published version is named. For~\cite{B92,BHZ,BKL,BOO07} they refer to author manuscripts, in the last case hal-00483066, and for~\cite{Co} to the retypeset version on the author's website.

\section{The dynamical system}\label{sec:system}

\subsection{Arithmetic data}

Let $s$ be the real root of $s^3=s+1$ and let $r=\sqrt2$. The ring $\O=\Z[s,r]\subset\R$ is free of rank six over $\Z$, with basis $(e_0,\dots,e_5)=(1,s,s^2,r,sr,s^2r)$. Let $\lambda\colon\O\to\Z$ be the coefficient of $e_3=r$.

Put $\Lam=\O^2$, a free abelian group of rank twelve, and let $\pi\colon\Lam\to\R^2$ be the inclusion. Its image is dense because $\Z+\Z\sqrt2$ is dense in $\R$. For $g=(g_1,g_2)$ and $h=(h_1,h_2)$ in $\Lam$ write $\det(g,h)=g_1h_2-g_2h_1$ and
\begin{equation*}
u_0(g,h)=\lambda(\det(g,h)).
\end{equation*}
This is an alternating form $\Lam\times\Lam\to\Z$. We use the same notation $\det$ for vectors in $\R^2$.

Fix the eight slopes
\begin{equation*}
\begin{array}{ll}
t_0=(1+s)r, & t_1=1+r,\\
t_2=s+(1+s+s^2)r, & t_3=1+s,\\
t_4=s^2+(s+s^2)r, & t_5=1+s^2+(s+s^2)r,\\
t_6=s+s^2, & t_7=(1+s+s^2)(1+r).
\end{array}
\end{equation*}
For $0\le i\le 7$ let $\ell_i(x,y)=y-t_ix$ and $v_i=(1,t_i)$, and let $\ell_8(x,y)=x$ and $v_8=(0,1)$. We regard $\ell_i$ both as a map $\Lam\to\O$ and as a linear form on $\R^2$, and write $D_{ij}=\det(\ell_i,\ell_j)$ for the determinant of the coefficient vectors. All $D_{ij}$ with $i\ne j$ are nonzero. Write $\Lam_i=\ker(\ell_i\colon\Lam\to\O)$; it contains $\O v_i$.

\subsection{Lines, offsets and cut functions}

Given real numbers $o_0,\dots,o_8$, called offsets, the \emph{line} $(i,a)$ for $a\in\O$ is the affine line $\{p\in\R^2:\ell_i(p)=o_i+a\}$. Translation by $\pi g$ carries the line $(i,a)$ to $(i,a+\ell_i(g))$. A point $p$ lies on the \emph{upper side} of $(i,a)$ if $\ell_i(p)\ge o_i+a$.

\begin{definition}\label{def:cut}
A function $f$ on $\R^2$ with values in a set with a zero element is a \emph{cut function} if it vanishes outside a bounded set and there is a finite set $L$ of lines such that $f(p)=f(q)$ whenever $p$ and $q$ lie on the same side of every line in $L$. The \emph{area group} $\Gamma\subset\R$ is the group generated by the integrals $\int_{\R^2}f$ of integer-valued cut functions.
\end{definition}

A \emph{symbolic expression} is a formal sum
\begin{equation*}
S=x+\sum_{q=2}^{8}y_q\,o_q+\sum_{2\le q\le q'\le 8}z_{qq'}\,o_qo_{q'}
\end{equation*}
with coefficients in $\O$. We choose the offsets as follows. Put $o_0=o_1=0$ and $o_i=\theta^{3^i}$ for $2\le i\le 8$. Substituting these powers turns a symbolic expression into a polynomial in $\theta$ with coefficients in $\O$, in which the constant term and each linear term go to powers that no other monomial reaches. There are countably many symbolic expressions, so we may fix a real number $\theta$ that is a root of none of the nonzero polynomials arising in this way. If a symbolic expression vanishes at the resulting offsets, then its coefficients $x$ and $y_q$ vanish. From now on the offsets are fixed in this way, although the construction of the system in Section~\ref{sec:torus} works for arbitrary offsets.

\begin{lemma}\label{lem:simple}
No point of the plane lies on three distinct lines.
\end{lemma}

\begin{proof}
Three concurrent lines $(i,a)$, $(j,b)$, $(k,c)$ belong to distinct families and satisfy
\begin{equation*}
D_{kj}(o_i+a)+D_{ik}(o_j+b)-D_{ij}(o_k+c)=0.
\end{equation*}
At least one of $i,j,k$ is at least $2$, and the coefficient of the corresponding offset is a nonzero determinant, contradicting the choice of $\theta$.
\end{proof}

\subsection{The cut torus}\label{sec:torus}

Split $\Lam=\Lam'\oplus G$, where $\Lam'=\Z(1,t_0)+\Z(0,1)$ and $G\cong\Z^{10}$ is spanned by $(e_k,0)$ and $(0,e_k)$ for $1\le k\le 5$. For $m=(m_1,m_2)\in\Z^2$ write $[m]=m_1(1,t_0)+m_2(0,1)\in\Lam'$, and for $h\in\Lam$ write $h_G$ for its component in $G$. The translates of the parallelogram
\begin{equation*}
F_0=\{p\in\R^2:0\le\ell_8(p)-o_8<1,\ 0\le\ell_0(p)-o_0<1\}
\end{equation*}
by $\pi(\Lam')$ tile the plane. This parallelogram is bounded by four lines and has area one. For $p\in\R^2$ let $m(p)\in\Z^2$ be the index with $p-\pi[m(p)]\in F_0$ and put $\bar p=p-\pi[m(p)]$.

Let $\mathcal L$ be the countable set of all lines. The \emph{code} $\kappa(p)\in\{0,1\}^{\mathcal L}$ records, for each line, whether $p$ lies on its upper side. Define
\begin{equation*}
X=\overline{\{(p,\kappa(p)):p\in F_0\}}\subseteq\R^2\times\{0,1\}^{\mathcal L},
\end{equation*}
write $\mathrm{pos}\colon X\to\R^2$ for the first projection, and let $\iota(p)=(\bar p,\kappa(\bar p))\in X$ for $p\in\R^2$. Let $\mu$ be the image of Lebesgue measure on $F_0$ under $\iota$.

For $h\in\Lam$ and $p\in F_0$, the index $m(p+\pi h)$ takes at most four values and is determined by the sides of $p$ relative to finitely many lines. Hence it extends to a locally constant function $m_h$ on $X$. For $x=(p,\kappa)\in X$ put $h'=h-[m_h(x)]$ and
\begin{equation*}
h\cdot x=\bigl(p+\pi h',\ (l\mapsto\kappa(l-h'))\bigr),
\end{equation*}
where $l-h'$ is the translate of the line $l$ by $-\pi h'$. This continuous map sends $\iota(p)$ to $\iota(p+\pi h)$ and therefore preserves $X$. By continuity it defines an action of $\Lam$ on $X$ in which $\Lam'$ acts trivially. We restrict it to $G$.

\begin{proposition}\label{prop:system}
The space $X$ is a Cantor set, the action of $G\cong\Z^{10}$ on $X$ is free and minimal, $\mu$ is an invariant Borel probability measure, and $\freq\subseteq\Gamma$.
\end{proposition}

\begin{proof}
The space $X$ is compact and metrizable. If two points of $X$ have the same code, then for each $i$ no line of family $i$ separates their positions, so the positions agree by density of $\O$ in $\R$. Thus $X$ embeds in $\{0,1\}^{\mathcal L}$ and is totally disconnected, and the cylinder sets fixing finitely many bits form a basis of clopen sets.

Let $p\in F_0$ and let $L$ be a finite set of lines containing the four sides of $F_0$. Choose a direction $w$ in which all nine forms $\ell_i$ increase. For small $t>0$ the point $p+tw$ lies strictly on the same side of each line in $L$ as $p$. The set $V$ of points strictly on those sides is therefore a nonempty open subset of $F_0$, and every point of $X$ with position in $V$ has the same bits on $L$ as $\iota(p)$. Consequently every nonempty open subset of $X$ contains $\mathrm{pos}^{-1}(V)$ for some nonempty open $V\subseteq F_0$. In particular $X$ has no isolated points.

If $g\cdot x=x$ for $g\in G$, then $\pi(g)\in\pi(\Lam')$, so $g=0$ because $\pi$ is injective. For minimality, take $x\in X$ and a nonempty open $U\subseteq X$ with $\mathrm{pos}^{-1}(V)\subseteq U$ as above. By density of $\pi(\Lam)$ there is $h\in\Lam$ with $\mathrm{pos}(x)+\pi h\in V$, and then $m_h(x)=0$ and $h_G\cdot x=h\cdot x\in U$.

Translation followed by reduction modulo $\pi(\Lam')$ preserves Lebesgue measure on $F_0$, so $\mu$ is invariant. Finally, a continuous $f\colon X\to\Z$ is constant on the members of a finite cover by cylinders. Hence $f\circ\iota$ depends on $F_0$ only on finitely many lines, its extension by zero to $\R^2$ is a cut function, and $\int_X f\,d\mu$ is the integral of that extension.
\end{proof}

The inclusion $\freq\subseteq\tau_\mu(K_0(C(X)\rtimes G))$ is classical~\cite[Proposition~2.5]{KP}: the characteristic function of a clopen set $U$ is a projection in $C(X)$ with trace $\mu(U)$. It is proved in \lean{Oper/\allowbreak{}Operators}.

\begin{remark}\label{rem:hull}
The construction resembles the description of hulls of cut-and-project patterns as cut tori in~\cite[Section~3.4]{BHZ} and their identification with mapping tori of Cantor systems in~\cite[Corollary~I.10.10]{FHK}. We do not establish such an identification for $X$.
\end{remark}

\section{An integer-valued functional on areas}\label{sec:area}

The aim of this section is the following bound.

\begin{proposition}\label{prop:gamma}
There are a subgroup $\Delta\subseteq\R$ containing $\Gamma$ and a homomorphism $\varphi\colon\Delta\to\Z$ such that, for all $g,h\in\Lam$, the number $\det(g,h)$ lies in $\Delta$ and $\varphi(\det(g,h))=M^2u_0(g,h)$, where $M=1017000775$.
\end{proposition}

\begin{corollary}\label{cor:half}
If $\chi\in\Delta$ and $\varphi(\chi)$ is odd, then $\chi/2\notin\Gamma$.
\end{corollary}

\begin{proof}
Otherwise $\varphi(\chi)=2\varphi(\chi/2)$ would be even.
\end{proof}

\subsection{Areas as flows}

For a line $l=(i,a)$ let $c_l=o_i+a$ be its level and let $b_l$ be its base point, namely $(0,c_l)$ if $i<8$ and $(c_l,0)$ if $i=8$. For a point $v$ put $\mathrm{pot}_l(v)=\frac12\det(b_l,v)$. For non-parallel lines $l,m$ let $v_{lm}$ be their intersection.

\begin{lemma}\label{lem:flow}
Let $f$ be an integer-valued cut function. There are a finite set $L$ of lines and a map $n\colon L\times L\to\Z$ with $n(l,m)=-n(m,l)$, with $n(l,m)=0$ for parallel $l,m$, and with $\sum_m n(l,m)=0$ for every $l$, such that
\begin{equation*}
\int_{\R^2}f=\sum_{l,m\in L}n(l,m)\,\mathrm{pot}_l(v_{lm}).
\end{equation*}
\end{lemma}

\begin{proof}
Let $L$ be a finite set of lines on whose cells $f$ is constant. Choose $\eta\in\R$ such that in the coordinates $(p_1,p_2)=(\xi+\eta\zeta,\zeta)$ no line is vertical and distinct crossings of lines in $L$ have distinct abscissae $\xi$. This change of coordinates preserves area and determinants. Write each line $l\in L$ as $\zeta=\alpha_l\xi+\gamma_l$ and put $P_l(\xi)=\alpha_l\xi^2/2+\gamma_l\xi$.

For a compactly supported step function $g$ on $\R$ with jumps $\Delta g(\xi_0)=g(\xi_0+)-g(\xi_0-)$ and an affine weight $w$ with primitive $W$, one has $\int g\,w=-\sum_{\xi_0}\Delta g(\xi_0)W(\xi_0)$. Applying this in the variable $\zeta$ gives $\int f\,d\zeta=-\sum_l j_l(\xi)(\alpha_l\xi+\gamma_l)$, where $j_l(\xi)$ is the jump of $f$ across $l$ at abscissa $\xi$. Each $j_l$ is a compactly supported step function that jumps only at crossings on $l$. Applying the formula again gives
\begin{equation*}
\int f=\sum_{l}\sum_{\xi_0}\Delta j_l(\xi_0)\,P_l(\xi_0).
\end{equation*}
Put $n(l,m)=-\Delta j_l(\xi(v_{lm}))$. The jumps of each $j_l$ sum to zero. At each abscissa the jumps $j_l(\xi)$ also sum to zero, and by Lemma~\ref{lem:simple} and the choice of $\eta$ only two of them change at a given crossing. Hence $n$ is antisymmetric.

If $\xi_l$ is the abscissa of $b_l$, a direct computation gives $\mathrm{pot}_l(v)=-P_l(\xi)+\frac12\xi_l\gamma_l+\frac12\xi\zeta$ for $v$ on $l$ with coordinates $(\xi,\zeta)$. The second term depends only on $l$ and cancels because $\sum_m n(l,m)=0$. The third is symmetric in $l$ and $m$ and cancels by antisymmetry.
\end{proof}

The details of this computation are in \lean{Arith/\allowbreak{}Step}, \lean{Arith/\allowbreak{}Sweep}, \lean{Arith/\allowbreak{}Flow} and \lean{Arith/\allowbreak{}Area}.

\subsection{The functional}

Define weights $\tau_q,\omega_q\in\O$ by
\begin{equation*}
\tau_2=\tau_6=(1+s^2)r,\qquad \tau_3=\tau_4=\tau_7=\tau_8=(s+s^2)r,\qquad \tau_0=\tau_1=\tau_5=0,
\end{equation*}
and $\omega_q=(s+s^2)r$ for $q<8$, $\omega_8=(1+s+s^2)r$. On symbolic expressions put
\begin{equation*}
\Phi(S)=\lambda(x)+\tfrac12\sum_{q=2}^{8}\lambda(\tau_qy_q)\in\tfrac12\Z,
\end{equation*}
ignoring the quadratic terms. By the choice of $\theta$, $\Phi$ is a well-defined homomorphism on the group of values of symbolic expressions.

Let $\Delta$ be the group of real numbers $t$ such that $2M^2t$ is the value of a symbolic expression $S$ for which $\frac12\Phi(S)$ is an integer, and put $\varphi(t)=\frac12\Phi(S)$ in that case. Thus $\varphi=M^2\Phi$ wherever both are defined. For $x\in\O$ we have $x\in\Delta$ and $\varphi(x)=M^2\lambda(x)$.

\subsection{Corner values}

For each $i$ let $\beta_i=(0,1)$ if $i<8$ and $\beta_8=(1,0)$, so that $b_l=c_l\beta_i$, and let $\delta_i=(\ell_i'',-\ell_i')$ where $\ell_i=(\ell_i',\ell_i'')$. Put $A_{ij}=\det(\beta_i,\delta_j)$. Then $A_{ii}=-1$. If $l=(i,a)$ and $m=(j,b)$ with $i\ne j$, $c=c_l$ and $d=c_m$, Cramer's rule gives $D_{ij}v_{lm}=c\,\delta_j-d\,\delta_i$ and therefore
\begin{equation}\label{eq:corner}
2D_{ij}\bigl(\mathrm{pot}_l(v_{lm})-\mathrm{pot}_m(v_{lm})\bigr)=A_{ij}c^2+2cd+A_{ji}d^2.
\end{equation}

For $d=d_0+d_1s+d_2s^2+(d_3+d_4s+d_5s^2)r$ put $\rho(d)=(d_3+(d_4+d_5)s+d_4s^2)r$. Expanding in coordinates shows
\begin{equation*}
\lambda(de^2)\equiv\lambda(\rho(d)e)\pmod 2\qquad(d,e\in\O).
\end{equation*}

\begin{lemma}\label{lem:cert}
For all $i\ne j$ in $\{0,\dots,8\}$, the element $D_{ij}$ divides $M$ in $\O$ and
\begin{equation*}
\rho(D_{ij}A_{ij})+\tau_iA_{ij}+\tau_j\equiv D_{ij}\,\omega_i\pmod{2\O}.
\end{equation*}
\end{lemma}

\begin{proof}
Both assertions are finite computations in $\O$ over the $72$ ordered pairs, the first with explicit candidates for the quotients $M/D_{ij}$. They are checked by the Lean kernel in \lean{cert\_\allowbreak{}inv} and \lean{cert\_\allowbreak{}resid} and again by the script accompanying this paper. The integer $M$ is odd, as the next proof requires.
\end{proof}

\begin{lemma}\label{lem:corner}
Let $l=(i,a)$ and $m=(j,b)$ with $i\ne j$, and put $K_{lm}=\mathrm{pot}_l(v_{lm})-\mathrm{pot}_m(v_{lm})$. Then $2M^2K_{lm}$ is the value of a symbolic expression, the number $\kappa_{lm}=2M^2\Phi(K_{lm})$ is an integer, and
\begin{equation*}
\kappa_{lm}\equiv\lambda(\omega_ia)+\lambda(\omega_jb)\pmod 2.
\end{equation*}
\end{lemma}

\begin{proof}
Write $D=D_{ij}$, $A=A_{ij}$, $B=A_{ji}$, $w=M/D\in\O$, $e=wa$ and $g=wb$. By~\eqref{eq:corner},
\begin{equation*}
2M^2K_{lm}=D\bigl(A\,(w(o_i+a))^2+2\,w(o_i+a)\,w(o_j+b)+B\,(w(o_j+b))^2\bigr).
\end{equation*}
Expanding and using $Dw=M$ yields
\begin{equation*}
\kappa_{lm}=\lambda\bigl(D(Ae^2+2eg+Bg^2)\bigr)+M\bigl[\lambda(\tau_i(Ae+g))+\lambda(\tau_j(Bg+e))\bigr].
\end{equation*}
Modulo $2$ the terms involving $e$ contribute $\lambda((\rho(DA)+\tau_iA+\tau_j)e)$, which by Lemma~\ref{lem:cert} is $\lambda(D\omega_ie)=\lambda(M\omega_ia)\equiv\lambda(\omega_ia)$. The terms involving $g$ are treated in the same way with $i$ and $j$ exchanged, since $D_{ji}=-D_{ij}$ and signs do not matter modulo $2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:gamma}]
Let $f$ be an integer-valued cut function and $n$ as in Lemma~\ref{lem:flow}. By antisymmetry, $\int f=\sum n(l,m)K_{lm}$, the sum running over pairs in which the family of $l$ precedes that of $m$. Hence $2M^2\Phi(\int f)=\sum n(l,m)\kappa_{lm}$ is an integer. Modulo $2$, Lemma~\ref{lem:corner} turns this into $\sum_{l,m}n(l,m)\lambda(\omega_ia)$ over all ordered pairs, where $l=(i,a)$, and this vanishes because $\sum_m n(l,m)=0$. So $\int f\in\Delta$ and $\Gamma\subseteq\Delta$. The formula for $\varphi\circ\det$ was noted above.
\end{proof}

\section{Surface families and a cobordism group}\label{sec:cob}

We now prepare the construction of an equivariant family of surfaces whose integrated Euler characteristic $\chi$ lies in $\Delta$ and has $\varphi(\chi)$ odd. The surfaces are combinatorial and carry no embedding in the plane. Only the dependence of their cells on a parameter $p\in\R^2$ is geometric.

\subsection{Surface families}

A \emph{rotation system} on a set of darts consists of a permutation $\nu$ (the next dart along a face) and a fixed-point-free involution $\iota_0$ (the opposite dart). Faces are the cycles of $\nu$, edges the cycles of $\iota_0$, and vertices the cycles of $\sigma=\nu\circ\iota_0$, which rotates around the initial vertex. We say that a function of $p\in\R^2$ is \emph{local} if it is constant on the cells cut out by finitely many lines.

\begin{definition}\label{def:surf}
A \emph{surface family} consists of a finite set of dart types and, for each $p\in\R^2$, a rotation system $S_p$ on a set of darts $(t,g)$ with $t$ a type and $g\in\Lam$, such that
\begin{enumerate}
\item translation $(t,g)\mapsto(t,g+h)$ is an isomorphism $S_p\to S_{p+\pi h}$ for every $h\in\Lam$;
\item for each type $t$, the presence of $(t,0)$ in $S_p$ and its images under $\nu$ and $\iota_0$ depend locally on $p$, and $(t,0)$ is present only for $p$ in a bounded set;
\item the lengths of all face and vertex cycles are bounded uniformly in $p$.
\end{enumerate}
Its \emph{Euler characteristic} is
\begin{equation*}
\chi(S)=\sum_t\int\Bigl(\frac1{\deg v(t,p)}+\frac1{\deg f(t,p)}-\frac12\Bigr)\,dp,
\end{equation*}
where the integral runs over the set where $(t,0)$ is present, and $v(t,p)$, $f(t,p)$ are its vertex and face.
\end{definition}

The integrand charges each dart with a share of its vertex, face and edge, and $\chi(S)$ integrates these shares over one representative of each orbit of darts. Loops and vertices of degree one are allowed.

\subsection{Path systems}

Write $h_i(p)=\ell_i(p)-o_i$. The comparison $h_i(p)\ge\ell_i(g)$ for $g\in\Lam$ is the side of $p$ relative to the line $(i,\ell_i(g))$. For $\ell_i(w)\ne0$, say that $g$ lies in the \emph{slab} of $(i,w)$ at $p$ if $0\le h_i(p)-\ell_i(g)<\abs{\ell_i(w)}$. Each coset $g+\Z w$ has exactly one element in this slab.

A \emph{base} is a pair $(x,c)$ in $\Lam$ with $\det(x,c)\ne0$ and $x\in\Lam_i$ for some $i$. Attach to it a second family $j$: the family containing $c$ if there is one, and otherwise $j=8$, or $j=0$ when $i=8$. The vector $g\in\Lam$ is \emph{present} at $p$ if it lies in the slab of $(i,c)$ and in the slab of $(j,x)$. Since $\ell_i(x)=0$, each coset of $\langle x,c\rangle=\Z x+\Z c$ contains exactly one present vector, found by adjusting first along $c$ and then along $x$. We denote it by $\rep(g)$, suppressing $p$ and the base. The set of $p$ at which $0$ is present has area
\begin{equation*}
\frac{\abs{\ell_i(c)\,\ell_j(x)}}{\abs{D_{ij}}}=\abs{\det(x,c)},
\end{equation*}
because $D_{ij}\det(x,c)=\ell_i(x)\ell_j(c)-\ell_j(x)\ell_i(c)$. For nonzero $x\in\Lam_i$ we also note that $\det(x,w)=\xi_x\,\ell_i(w)$ for a constant $\xi_x\ne0$ independent of $w$.

A \emph{path system} is given by a base $(x,c)$ and a step $y\in\Lam$ outside the rational span of $x$ and $c$. At each $p$ its vertices are the present vectors, with an oriented edge from $g$ to $\rep(g+\sgn\det(x,c)\cdot y)$. Each vertex has exactly one outgoing and one incoming edge, and no edge is a loop. We identify path systems having the same edges at every $p$. Let $\mathcal C$ be the free abelian group on these systems, with one generator for each pair consisting of a system and its reverse, and let $\langle x,c,y\rangle\in\mathcal C$ be the signed generator of $(x,c,y)$. Directly from the definition,
\begin{equation}\label{eq:basic}
\begin{aligned}
\langle x,c,y+mx+nc\rangle&=\langle x,c,y\rangle\quad(m,n\in\Z),\qquad
\langle x,c,-y\rangle=-\langle x,c,y\rangle,\\
\langle c,x,y\rangle&=-\langle x,c,y\rangle\quad\text{if }(c,x)\text{ is also a base}.
\end{aligned}
\end{equation}
For the last identity, the two bases have the same present vectors and opposite signs of the determinant.

\subsection{Pieces}

\begin{definition}\label{def:piece}
A \emph{piece} $\Pi$ consists of finitely many \emph{slots}, each carrying an oriented path system, and a finite set of triangle types. For each $p$ it specifies a set of oriented triangles $(t,g)$, with $t$ a type and $g\in\Lam$ an anchor, subject to the following.
\begin{enumerate}
\item Each corner is labelled by a slot and an element of $\Lam$.
\item Whether side $k\in\{0,1,2\}$ of a triangle lies on the boundary depends only on its type. A boundary side runs along an edge of one slot in the direction of that slot, and every edge of every slot carries exactly one boundary side.
\item Interior sides are paired by a fixed-point-free involution matching opposite sides.
\item There is a bounded function $\varrho$ with values in $\mathbb N$ on the sides present at $p$ such that $\varrho(\sigma(d))<\varrho(d)$ for every interior side $d$, where $\sigma(d)$ is the side following the opposite of $d$.
\item All data are equivariant under $\Lam$ and local in $p$, and each triangle $(t,0)$ is present only over a bounded set.
\end{enumerate}
The \emph{boundary} $\partial\Pi\in\mathcal C$ is the sum of the generators of the slots. The Euler characteristic is
\begin{equation*}
\chi(\Pi)=\sum_t\frac{\beta_t-1}2\,\abs{\{p:(t,0)\text{ is present at }p\}},
\end{equation*}
where $\beta_t$ is the number of boundary sides of type $t$. We require $\chi(\Pi)\in\Delta$ and call the parity of $\varphi(\chi(\Pi))$ the \emph{charge} of $\Pi$.
\end{definition}

By condition (iv), following $\sigma$ from any side leads after boundedly many steps to a boundary side. The label is unchanged along the way, so this is the outgoing boundary side at the same label. We call the sides leading to a given outgoing boundary side its \emph{fan}.

\begin{lemma}\label{lem:glue}
If $\partial\Pi=0$, there is a surface family $S$ with $\chi(S)\in\Delta$ and $\varphi(\chi(S))=\varphi(\chi(\Pi))$.
\end{lemma}

\begin{proof}
Pair the slots so that paired slots carry opposite path systems, and join each boundary side to the boundary side running along the opposite edge in the paired slot. This gives a rotation system on the sides of the triangles. Following $\sigma$ from a boundary side leaving a vertex $g$ leads into the fan of the paired slot at $g$ and through it to its outgoing boundary side, and then back through the first fan. Every side reaches an outgoing boundary side by condition (iv). Hence every vertex cycle contains exactly two boundary sides and has bounded length. Equivariance and locality are inherited.

All faces are triangles, so $1/\deg f-1/2=-1/6$. For the vertex term, let each dart send mass $1/(2\deg v)$ to each of the two boundary sides in its cycle. Each dart sends $1/\deg v$ in total and each boundary side receives $1/2$. Only finitely many differences of anchors occur in a cycle, and summing over types and integrating over $p$ is invariant under translating the receiving dart back to anchor $0$. Therefore $\chi(S)$ is the sum over side types of $1/2-1/6$ or $-1/6$ times the area of presence, which is $\chi(\Pi)$. See \lean{Shared/\allowbreak{}Orbit}, \lean{Shared/\allowbreak{}Net}, \lean{Shared/\allowbreak{}Transport} and \lean{Shared/\allowbreak{}Glue}.
\end{proof}

Disjoint unions of pieces add boundaries and charges. Reversing the orientation of all triangles and slots negates the boundary and preserves $\varphi(\chi(\Pi))$; the reversed fans are traversed in the opposite order. Consequently the set $\mathcal R$ of pairs $(\partial\Pi,\text{charge of }\Pi)$ is a subgroup of $\mathcal C\times\Z/2$. Put
\begin{equation*}
Q=(\mathcal C\times\Z/2)/\mathcal R,
\end{equation*}
let $T(x,c,y)\in Q$ be the class of $(\langle x,c,y\rangle,0)$ and let $\eps\in Q$ be the class of $(0,1)$. Then $2\eps=0$, the identities~\eqref{eq:basic} hold for $T$, and a piece with boundary $z$ and charge $k$ gives the relation $[z]+k\eps=0$, where $[z]$ is the class of $(z,0)$.

\begin{lemma}\label{lem:sound}
If $\eps=0$ in $Q$, there is a surface family $S$ with $\chi(S)\in\Delta$ and $\varphi(\chi(S))$ odd.
\end{lemma}

\begin{proof}
Some piece has zero boundary and odd charge. Apply Lemma~\ref{lem:glue}.
\end{proof}

The next three constructions produce relations in $Q$. In each we describe the triangles for one choice of global orientation. If the resulting boundary is the negative of the one required, we reverse the piece. The routine verification of equivariance, locality and the pairing conditions is carried out in the Lean files cited.

\subsection{The pair of pants}

\begin{lemma}\label{lem:pants}
If $(x,c,a)$, $(x,c,b)$ and $(x,c,a+b)$ are path systems, then
\begin{equation*}
T(x,c,a+b)=T(x,c,a)+T(x,c,b)+u_0(x,c)\,\eps.
\end{equation*}
\end{lemma}

\begin{proof}
Take three slots $A,B,C$ over the base $(x,c)$ with steps $a$, $b$ and $-(a+b)$, before applying the sign of $\det(x,c)$. For each present $g$ and $(m,n)\in\Z^2$ write $A_{m,n}$ for the vertex $\rep(g+ma+nb)$ of slot $A$, and likewise for $B$ and $C$. Attach to the anchor $g$ the five triangles
\begin{equation*}
\begin{array}{llll}
0:&\ (B_{0,0},A_{-1,0},A_{0,0}) & 3:&\ (A_{0,0},C_{0,0},B_{0,0})\\
1:&\ (A_{0,0},C_{1,1},C_{0,0}) & 4:&\ (B_{0,0},C_{0,1},A_{-1,0})\\
2:&\ (C_{0,0},B_{0,-1},B_{0,0}). &&
\end{array}
\end{equation*}
Side $1$ of triangles $0,1,2$ is a boundary side. The interior sides are paired as follows, where $(t,k)$ denotes side $k$ of triangle $t$ at $g$ and a shift $(m,n)$ moves the anchor to $\rep(g+ma+nb)$:
\begin{equation*}
\begin{array}{ll}
(0,0)\leftrightarrow(4,2), & (0,2)\leftrightarrow(3,2),\\
(1,0)\leftrightarrow(4,1)\text{ shifted by }(1,0), & (1,2)\leftrightarrow(3,0),\\
(2,0)\leftrightarrow(4,0)\text{ shifted by }(0,-1), & (2,2)\leftrightarrow(3,1).
\end{array}
\end{equation*}
For instance, side $(4,1)$ at the shifted anchor runs from $C_{1,1}$ to $A_{0,0}$. Since sides are paired by type and anchor, the construction is valid even when $a$ and $b$ are dependent modulo $\langle x,c\rangle$. Around $A_{0,0}$ the rotation runs through $(0,2)$, $(3,0)$, $(1,0)$ at $g$ and then $(4,2)$, $(0,1)$ at $\rep(g+a)$. The other two fans are obtained by cyclic symmetry. Each triangle is present over a set of area $\abs{\det(x,c)}$. Triangles $3$ and $4$ have no boundary side and the others have one, so $\chi(\Pi)=-\abs{\det(x,c)}$ and the charge is $u_0(x,c)$ modulo $2$ by Proposition~\ref{prop:gamma}. See \lean{Shared/\allowbreak{}Pants}.
\end{proof}

\subsection{The ladder}

For $x,y\in\Lam_i$ linearly independent over $\Z$ and any $w\in\Lam$, put $L_{x,y}(w)=T(x,w,y)$ if $w\notin\Lam_i$ and $L_{x,y}(w)=0$ if $w\in\Lam_i$. In the first case $(x,w,y)$ is a path system.

\begin{lemma}\label{lem:ladder}
The map $L_{x,y}\colon\Lam\to Q$ is a homomorphism.
\end{lemma}

\begin{proof}
Fix $a,b\in\Lam$. If both lie in $\Lam_i$ there is nothing to prove. Consider for each $g\in\Lam$ the abstract triangle with corners $g_0=g$, $g_1=g+a$, $g_2=g+a+b$ and directed sides $g_k\to g_{k+1}$ (indices modulo $3$), with directions $a$, $b$ and $-(a+b)$. Call corner $k$ \emph{low} at $p$ if $\ell_i(g_k)\le h_i(p)$. A side goes \emph{up} if it leads from a low corner to one that is not low, and \emph{down} in the opposite case. Either no side is crossed or exactly one goes up and one goes down. Sides with direction in $\Lam_i$ are never crossed.

For each $k$ whose direction $d_k$ is not in $\Lam_i$ take a slot over the base $(x,w_k)$, where $(w_0,w_1,w_2)=(a,b,a+b)$, traversed with step $y$ if $\ell_i(d_k)>0$ and $-y$ otherwise. Because $\det(x,w)=\xi_x\ell_i(w)$, the total boundary is $\pm\bigl(\langle x,a,y\rangle+\langle x,b,y\rangle-\langle x,a+b,y\rangle\bigr)$ with vanishing terms omitted.

Let $j_0=8$, or $j_0=0$ if $i=8$. The anchors at $p$ are the $g$ in the slab of $(j_0,x)$ whose triangle is crossed. Side $k$ is crossed exactly when its lower corner lies in the slab of $(i,w_k)$. Hence, for fixed $k$, each coset of $\langle x,w_k\rangle$ contains exactly one anchor at which side $k$ is crossed, and $g\mapsto P_k(g)$, the representative in the base $(x,w_k)$ of the lower corner of side $k$, is a bijection from these anchors to the vertices of slot $k$. Moving the anchor by $y$ inside the slab of $(j_0,x)$ moves $P_k(g)$ by one step $y$. The second family of the base $(x,w_k)$ need not be $j_0$.

At each anchor $g$, with up side $k$ and down side $k'$, take the two triangles
\begin{equation*}
\bigl(P_k(g),P_k(g+y),P_{k'}(g+y)\bigr),\qquad\bigl(P_{k'}(g+y),P_{k'}(g),P_k(g)\bigr).
\end{equation*}
Their first sides are boundary sides, their third sides are paired with each other, and the rung joining $P_k(g+y)$ to $P_{k'}(g+y)$ is paired with the corresponding rung of the next anchor. Every triangle has one boundary side, so $\chi(\Pi)=0$. See \lean{Sobolev/\allowbreak{}Ladder}.
\end{proof}

\subsection{The exchange strip}

\begin{lemma}\label{lem:swap}
If $(x,u,v)$ and $(x,v,u)$ are path systems, then $T(x,u,v)+T(x,v,u)=0$.
\end{lemma}

\begin{proof}
Let $x\in\Lam_i$. Replacing $u$ or $v$ by its negative changes both classes by a sign, so we may assume $\alpha=\ell_i(u)>0$ and $\beta=\ell_i(v)>0$. Take slot $A$ over $(x,u)$ with step $v$ and slot $B$ over $(x,v)$ with step $u$. Both determinants $\det(x,u)$ and $\det(x,v)$ have the sign of $\xi_x$, so the boundary is $\pm(\langle x,u,v\rangle+\langle x,v,u\rangle)$.

Work in one coset of $\langle x,u,v\rangle$. For a vertex $g$ of $A$ and a vertex $h$ of $B$ in this coset, the cosets $g+\langle x,u\rangle$ and $h+\langle x,v\rangle$ meet in a coset of $\langle x\rangle$. Let $E(g,h)=h_i(p)-\ell_i(z)$ for $z$ in that intersection. Comparisons of $E(g,h)$ with integer combinations of $\alpha$ and $\beta$ are comparisons with lines of family $i$. Write $g^+=\rep(g+v)$ in $A$ and $h^+=\rep(h-u)$ in $B$. Then
\begin{equation*}
E(g^+,h)=E(g,h)-\beta,\qquad E(g,h^+)=E(g,h)+\alpha.
\end{equation*}
Call $(g,h)$ a \emph{rung} if $-\alpha\le E(g,h)<\beta$. Above a rung with value $E$ place the triangle $(g,g^+,h)$ if $E\ge\beta-\alpha$ and the triangle $(h^+,h,g)$ otherwise. In the first case the upper rung $(g^+,h)$ has value in $[-\alpha,0)$, and in the second the upper rung $(g,h^+)$ has value in $[0,\beta)$. Conversely, below a rung lies a triangle of the second kind if $E\ge0$ and of the first kind otherwise. For each $g$ there is exactly one $h$ with $E(g^+,h)\in[-\alpha,0)$, and for each $h$ exactly one $g$ with $E(g,h^+)\in[0,\beta)$. So each edge of either slot carries one triangle, anchored at $g$ or at $h$.

This is the standard triangulation of the strip between two interleaved sequences. Around a vertex of $A$ one passes through triangles of the second kind, each raising $E$ by $\alpha$, and around a vertex of $B$ through triangles of the first kind, each lowering $E$ by $\beta$. The fans therefore have length bounded in terms of $\alpha/\beta$. Each triangle has one boundary side and $\chi(\Pi)=0$. See \lean{Shared/\allowbreak{}SwapGeo} and \lean{Shared/\allowbreak{}Swap}.
\end{proof}

\begin{proposition}\label{prop:cob}
There exist an abelian group $Q$, an element $\eps\in Q$ with $2\eps=0$, and classes $T(x,c,y)\in Q$ for all path systems, satisfying~\eqref{eq:basic} and the relations of Lemmas~\ref{lem:pants}, \ref{lem:ladder} and~\ref{lem:swap}, such that $\eps=0$ implies the existence of a surface family $S$ with $\chi(S)\in\Delta$ and $\varphi(\chi(S))$ odd.
\end{proposition}

\section{Vanishing of the odd class}\label{sec:alg}

In this section $Q$, $\eps$ and $T$ are as in Proposition~\ref{prop:cob}. Multiples of $\eps$ depend only on the parity of the coefficient.

\subsection{Expansion over a fixed base}

\begin{lemma}\label{lem:expand}
Let $(x,c)$ be a base and $e=u_0(x,c)\,\eps$. There is a homomorphism $\Psi\colon\Lam\to Q$ with $\Psi(x)=\Psi(c)=0$ and $\Psi(v)=T(x,c,v)-e$ whenever $(x,c,v)$ is a path system. Consequently, if $v=\sum_lw_lf_l$ is such that $(x,c,v)$ is a path system, and $I$ is a set of indices with $f_l\in\{x,c\}$ for $l\notin I$ and $(x,c,f_l)$ a path system for $l\in I$, then
\begin{equation*}
T(x,c,v)=\sum_{l\in I}w_l\,T(x,c,f_l)+\Bigl(1-\sum_{l\in I}w_l\Bigr)e.
\end{equation*}
\end{lemma}

\begin{proof}
Let $H\subset\Lam$ be the set of vectors in the rational span of $x$ and $c$, and $\psi(v)=T(x,c,v)-e$ for $v\notin H$. By Lemma~\ref{lem:pants}, $\psi(a+b)=\psi(a)+\psi(b)$ when $a,b,a+b\notin H$. There is a vector outside $H$, and every such vector has infinite order modulo $H$. Hence for any finite subset $F$ of $\Lam$ there is $w$ with $v+w\notin H$ for all $v\in F$. Put $\Psi(v)=\psi(v+w)-\psi(w)$ with $w,v+w\notin H$. If $w'$ is another choice and $v+w+w'\notin H$, expanding $\psi(v+w+w')$ in two ways shows agreement; in general pass through a third choice. Then $\Psi(u+v)=[\psi(u+v+w)-\psi(v+w)]+[\psi(v+w)-\psi(w)]=\Psi(u)+\Psi(v)$. For $v\notin H$ we get $\Psi(v)=\psi(v)$, and $\Psi(x)=\psi(w+x)-\psi(w)=0$ by~\eqref{eq:basic}, likewise for $c$. The expansion formula follows by applying $\Psi$ to $v$.
\end{proof}

\subsection{The frame}

Let $f_k=e_k(1,t_0)\in\Lam_0$ and $f_{6+k}=(0,e_k)\in\Lam_8$ for $0\le k\le5$. This is a basis of $\Lam$, split into two halves. A direct computation gives $u_0(f_k,f_l)\equiv1\pmod 2$ if and only if $l=k^*$, where $(0^*,\dots,5^*)=(9,11,10,6,8,7)$ and $k^{**}=k$. For $v\in\Lam$ write $v=\sum_kv_kf_k$ and $\norm v=\sum_kv_k$.

For $1\le i\le7$ and $0\le k\le5$ the vector $e_k(1,t_i)\in\Lam_i$ equals $f_k+(0,e_k(t_i-t_0))$. For any two indices, each of these $42$ vectors has a nonzero coordinate elsewhere. Hence no frame vector $f_l$ with $l\ne k$ lies in the rational span of $f_k$ and such a vector. Moreover, no frame vector lies in $\Lam_i$, so for distinct $b,c$ among these vectors $c$ lies outside the rational span of $f_k$ and $b$.

For indices $k,l,m$ define $[k,l,m]\in Q$ to be zero if two indices coincide or all three lie in the same half. Otherwise let $o$ be the index alone in its half and $i,j$ the other two, ordered so that $(o,i,j)$ is a cyclic permutation of $(k,l,m)$, and put $[k,l,m]=T(f_o,f_i,f_j)$.

\begin{lemma}\label{lem:alt}
For $o$ alone in its half, $[o,j,i]=-[o,i,j]$. Moreover $[k,l,m]=T(f_k,f_l,f_m)$ whenever $(f_k,f_l,f_m)$ is a path system.
\end{lemma}

\begin{proof}
The first assertion is Lemma~\ref{lem:swap}. For the second, $k$ and $l$ lie in different halves. If $m$ lies in the half of $l$ there is nothing to prove. If $m$ lies in the half of $k$, then $[k,l,m]=[l,m,k]=-[l,k,m]=-T(f_l,f_k,f_m)$, which equals $T(f_k,f_l,f_m)$ by~\eqref{eq:basic}.
\end{proof}

\subsection{The relation attached to a triple}

\begin{lemma}\label{lem:rel}
Let $1\le i\le7$ and let $a,b,c$ be elements of $\{e_k(1,t_i):0\le k\le5\}$ with $b\ne c$. Then in $Q$
\begin{equation*}
\sum_{k,l,m}a_kc_lb_m\,[k,l,m]+N(a,b,c)\,\eps=0,
\end{equation*}
where
\begin{equation*}
N(a,b,c)=\sum_ka_k\Bigl[(1-\norm c+c_k)\,b_{k^*}+c_{k^*}\,(1-\norm b+b_k+b_{k^*})\Bigr].
\end{equation*}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:ladder} and~\eqref{eq:basic},
\begin{equation*}
0=L_{b,c}(a)=\sum_ka_k\,T(b,f_k,c)=-\sum_ka_k\,T(f_k,b,c).
\end{equation*}
Fix $k$. Since $u_0(f_k,b)\equiv b_{k^*}\pmod 2$, Lemma~\ref{lem:expand} with $I$ the complement of $\{k\}$ gives
\begin{equation*}
T(f_k,b,c)=\sum_{l\ne k}c_l\,T(f_k,b,f_l)+(1-\norm c+c_k)\,b_{k^*}\,\eps.
\end{equation*}
We claim that for $l\ne k$
\begin{equation*}
T(f_k,b,f_l)=-\sum_mb_m\,[k,l,m]+\delta_{l,k^*}(1-\norm b+b_k+b_l)\,\eps.
\end{equation*}
If $f_l$ lies in the same half as $f_k$, then $T(f_k,b,f_l)=L_{f_k,f_l}(b)$, which equals $\sum_mb_mL_{f_k,f_l}(f_m)$. The terms with $f_m$ in that half vanish, and the others equal $T(f_k,f_m,f_l)=-[k,l,m]$. If $f_l$ lies in the other half, then $T(f_k,b,f_l)=-T(f_k,f_l,b)$, and Lemma~\ref{lem:expand} with $I$ the complement of $\{k,l\}$ gives the claim, using $[k,l,m]=0$ for $m\in\{k,l\}$. Substituting and summing over $k$ proves the lemma. All path systems used here are legitimate by the independence properties recorded above.
\end{proof}

\subsection{The cycle}

\begin{proposition}\label{prop:vanish}
In every group as in Proposition~\ref{prop:cob} one has $\eps=0$. Consequently there is a surface family $S$ with $\chi(S)\in\Delta$ and $\varphi(\chi(S))$ odd.
\end{proposition}

\begin{proof}
Table~\ref{tab:weights} in Appendix~\ref{app:weights} assigns an integer weight $W_i(j_1,j_2,j_3)$ to each family $1\le i\le7$ and each triple of indices $j_1<j_2<j_3$ in $\{0,\dots,5\}$; $126$ of these $140$ weights are nonzero. Multiply the relation of Lemma~\ref{lem:rel} for $a=e_{j_1}v_i$, $b=e_{j_2}v_i$, $c=e_{j_3}v_i$ by this weight and add. After collecting terms with Lemma~\ref{lem:alt}, the total coefficient of each of the $180$ symbols $[o,k,l]$ with $k<l$ vanishes, while the weighted sum of the numbers $N(a,b,c)$ is odd. Both facts are finite integer computations, checked by the Lean kernel in \lean{total\_\allowbreak{}false}, \lean{total\_\allowbreak{}true} and \lean{totalChi\_\allowbreak{}odd}, and again by the accompanying script. Hence $\eps=0$, and Proposition~\ref{prop:cob} supplies $S$.
\end{proof}

\begin{remark}\label{rem:cohom}
The example was first found by a different, informal argument, recorded in the documentation accompanying~\cite{Repo}. The present proof does not use it, and we recall its plan only as historical background. That argument follows the reduction of the range of the trace to the Chern character on the mapping torus used in~\cite{KP}, and looks for a half-integral top Chern character governed by a cup square, in the spirit of~\cite[Section~4]{LRT}. It assigns integer coefficients to triples of basis vectors in each $\Lam_i$, intended as coefficients of $3$-cycles. The weights in Table~\ref{tab:weights} coincide with the coefficients it assigns to seven of the families. In the present proof these weights cancel the symbols $[k,l,m]$.
\end{remark}

\section{Measured index theory over the crossed product}\label{sec:index}

The rest of the proof establishes the following statement.

\begin{theorem}\label{thm:half}
For every surface family $S$, the number $\chi(S)/2$ lies in $\tau_\mu(K_0(C(X)\rtimes G))$.
\end{theorem}

The idea is to compute $\chi(S)$ as the measured index of a de Rham--Dirac operator on the surface family, and then to halve this index by restricting to one eigenspace of the rotation of one-forms. This section collects the operator-algebraic tools. Section~\ref{sec:derham} builds a de Rham complex on a surface family and compares it with a complex of finite type, and Section~\ref{sec:proof} concludes.

We state what is used and summarize the arguments. Full proofs are in the Lean files cited below.

\subsection{The crossed product and its trace}

Write $\mathcal A=C(X)\rtimes G$, realized on $\mathcal H=L^2(X,\mu)\otimes\ell^2(G)$ as the norm closure of the $*$-algebra generated by multiplication by functions $f\in C(X)$ and by the unitaries $(u_h\xi)(x,g)=\xi((-h)\cdot x,g-h)$; compare~\cite[Section~3.1]{BM}. Let $\Omega=1_X\otimes\delta_0\in\mathcal H$ and $\tm(T)=\operatorname{Re}\inner{\Omega}{T\Omega}$, so that $\tm(\sum_gf_gu_g)=\operatorname{Re}\int f_0\,d\mu$. This functional is tracial on $\mathcal A$ (\lean{Oper/\allowbreak{}Operators}). We write $\tau_\mu(K_0(\mathcal A))$ for the subgroup of $\R$ generated by the numbers $\sum_i\tm(p_{ii})$, where $p$ runs over the self-adjoint projections in matrix algebras over $\mathcal A$. Appendix~\ref{app:lean} discusses the relation of these encodings to the usual definitions.

\subsection{Stabilization and the trace class}

Let $\mathcal E=\bigoplus_{b\in I}\mathcal H$ be a Hilbert sum of copies of $\mathcal H$, so that bounded operators on $\mathcal E$ are matrices of blocks. For finite $F\subset I$ let $e_F$ be the projection onto the copies in $F$. Let $\mathcal K$ be the norm closure of the operators supported on finitely many copies with all blocks in $\mathcal A$, and let $\mathcal M$ be its multiplier algebra, consisting of the bounded operators $T$ with $T\mathcal K\cup\mathcal KT\subseteq\mathcal K$. This is a unital $*$-algebra, closed under taking inverses (\lean{Oper/\allowbreak{}Mult}).

Let $\Omega_b$ be the vector $\Omega$ in copy $b$. An operator $S\in\mathcal K$ is \emph{Hilbert--Schmidt} if $\sum_b\norm{S\Omega_b}^2<\infty$. The linear span $\mathcal L^1$ of products of two such operators is a two-sided ideal of $\mathcal M$, the \emph{trace class}, and
\begin{equation*}
\tr(T)=\sum_b\operatorname{Re}\inner{\Omega_b}{T\Omega_b}
\end{equation*}
is a trace on it. Every operator in $\mathcal M$ supported on finitely many copies is trace class (\lean{Oper/\allowbreak{}TC}).

\begin{lemma}\label{lem:projtrace}
If $P\in\mathcal K$ is a Hilbert--Schmidt projection, then $\tr(P)\in\tau_\mu(K_0(\mathcal A))$.
\end{lemma}

\begin{proof}
Approximate $P$ by a self-adjoint operator $a$ supported on finitely many copies. Iterating the Newton step $a\mapsto 3a^2-2a^3$ produces a nearby projection $P'$ supported on the same copies, which is a projection in a matrix algebra over $\mathcal A$. Two Hilbert--Schmidt projections at distance at most $1/2$ have the same trace; this follows by expanding $(1-(P-P')^2)^{-1}P$ in a geometric series and using the trace property. See \lean{Oper/\allowbreak{}Frame}.
\end{proof}

\subsection{The measured index}

From now on subspaces of $\mathcal E$ are identified with their orthogonal projections, always assumed to lie in $\mathcal M$, and an operator $D\colon p\to q$ is an element of $\mathcal M$ with $D=qDp$.

\begin{definition}\label{def:index}
The operator $D\colon p\to q$ is \emph{Fredholm} if there is $R\colon q\to p$ such that some powers of $p-RD$ and $q-DR$ are trace class. Its \emph{index} is
\begin{equation*}
\ind(D)=\tr\bigl((p-RD)^N\bigr)-\tr\bigl((q-DR)^N\bigr)
\end{equation*}
for any $N\ge1$ for which both powers are trace class.
\end{definition}

Replacing $R$ by $R\sum_{k<N}(q-DR)^k$ gives a parametrix for which $N=1$ works. Two such parametrices differ by a trace class operator, and the index is independent of the choices. It vanishes on invertible operators, is additive under composition and orthogonal sums, changes sign under adjoints, and is invariant under trace class perturbations and under small norm perturbations. See \lean{Oper/\allowbreak{}Index}.

\begin{proposition}\label{prop:indtrace}
The index of every Fredholm operator lies in $\tau_\mu(K_0(\mathcal A))$.
\end{proposition}

\begin{proof}
If $f,g$ are projections with $f-g\in\mathcal L^1$, then $gf\colon f\to g$ is Fredholm with parametrix $fg$ and index $\tr(f-g)$. In particular $\tr(f-g)=0$ when $\norm{f-g}<1$.

Suppose first that $g$ commutes with every $e_F$. Choose $K=e_F$ so that $(1-K)(f-g)$ and $(f-g)(1-K)$ have small norm. Then $KfK$ is nearly a projection, and the Newton iteration gives a nearby projection $c\le K$. The projection $c+(1-K)g$ is close to $f$, so
\begin{equation*}
\tr(f-g)=\tr(c)-\tr(Kg),
\end{equation*}
which lies in $\tau_\mu(K_0(\mathcal A))$ by Lemma~\ref{lem:projtrace}.

Now let $D\colon p\to q$ be Fredholm, with a parametrix $R$ whose defects $s_0=p-RD$ and $s_1=q-DR$ are trace class. Work on three copies of $\mathcal E$, placing $p$ in the first and $q$ in the second. Conjugating $p$ by the invertible element $(1-R)(1+D)(1-R)$ gives the idempotent of~\cite[Section~2.1, (2.4)]{PS},
\begin{equation*}
e=q+s_0^2+s_0(R+s_0R)+s_1D-s_1^2,
\end{equation*}
for which $e-q$ is trace class with trace $\ind(D)$. Replace $e$ by the Kaplansky projection $f=ee^*(1+(e-e^*)(e^*-e))^{-1}$ onto its range. Since $f-e=f(e^*-e)$ and $e^*-e$ is trace class, $f-q$ is trace class and has the same trace.

Finally let $W$ be the partial isometry carrying the complement $1-q$ in the third copy onto $1-q$ in the second. Adding $W^*W$ to both $f$ and $q$ and conjugating by the symmetry exchanging the two ends of $W$ preserves the relative trace and turns $q+W^*W$ into the identity on the second copy, which commutes with every $e_F$. The first case applies. See \lean{Oper/\allowbreak{}IndexTrace}.
\end{proof}

\begin{lemma}\label{lem:halving}
Let $D\colon p\to q$ be Fredholm and let $J_0,J_1$ be skew-adjoint complex structures on $p$ and $q$ with $J_1D=DJ_0$. Suppose that $p,q,D,J_0,J_1$ commute with complex conjugation on $\mathcal E$. Then the restriction $D_+$ of $D$ to the $+i$ eigenspaces is Fredholm and $\ind(D_+)=\ind(D)/2$.
\end{lemma}

\begin{proof}
The projections onto the eigenspaces are $\frac12(p\mp iJ_0)$ and $\frac12(q\mp iJ_1)$. The operator $D$ is the orthogonal sum of $D_+$ and $D_-$, and conjugation exchanges the two summands while preserving the trace. See \lean{Oper/\allowbreak{}Halving}.
\end{proof}

\begin{lemma}\label{lem:cone}
Let $C_\bullet$ and $K_\bullet$ be bounded complexes $C_0\to C_1\to C_2$ and $K_0\xrightarrow{d_0}K_1\xrightarrow{d_1}K_2$ of subspaces, with all $C_i$ trace class. If there is a chain map $C_\bullet\to K_\bullet$ whose mapping cone is exact, then the operator
\begin{equation*}
(d_0,d_1^*)\colon K_0\oplus K_2\to K_1
\end{equation*}
is Fredholm with index $\tr(C_0)-\tr(C_1)+\tr(C_2)$.
\end{lemma}

\begin{proof}
Fold the mapping cone into a two-periodic complex between $K_0\oplus K_2\oplus C_1$ and $K_1\oplus C_0\oplus C_2$. By the open mapping theorem an exact bounded differential has a coercive Laplacian, so the folded operator of the cone is invertible and has index zero. It differs by trace class operators from $(d_0,d_1^*)$, regarded as an operator between the same spaces. Removing the summand $C_1$ from the source and $C_0\oplus C_2$ from the target raises the index by $\tr(C_0)-\tr(C_1)+\tr(C_2)$. See \lean{Oper/\allowbreak{}Cone}.
\end{proof}

\subsection{Equivariant kernels}

Operators on surface families are described fibrewise.

\begin{definition}\label{def:ker}
Fix a finite set $\mathcal T$ of types and a Hilbert space $\mathcal F=\ell^2(\mathcal I)$ with $\mathcal I$ countable. A \emph{site} is a pair $(t,g)\in\mathcal T\times\Lam$. A \emph{kernel} $K$ assigns to each $p\in\R^2$ and sites $a,b$ a bounded operator $K_p(a,b)$ on $\mathcal F$, acting on families by $(K_px)(a)=\sum_bK_p(a,b)x(b)$, such that
\begin{enumerate}
\item $K_{p+\pi h}(a+h,b+h)=K_p(a,b)$;
\item there is a finite set of differences $g'-g$ and $K_p((t,g),(t',g'))=0$ for all other differences;
\item each entry depends locally on $p$, and for each $t$ the row of $(t,0)$ vanishes outside a bounded set of $p$.
\end{enumerate}
\end{definition}

Kernels are closed under linear combinations, fibrewise composition and the adjoint $(K^*)_p(a,b)=K_p(b,a)^*$. A kernel is \emph{real} if its entries commute with complex conjugation. If all entries take values in the span of a finite set $F\subset\mathcal I$ of basis vectors, put
\begin{equation*}
\tr(K)=\sum_{t\in\mathcal T}\sum_{i\in F}\operatorname{Re}\int_{\R^2}\bigl(K_p((t,0),(t,0))\bigr)_{ii}\,dp.
\end{equation*}

\begin{proposition}\label{prop:transfer}
Let $\mathcal E=\bigoplus_{(t,m)\in\mathcal T\times\Z^2}L^2(X\times G;\mathcal F)$, decomposed into copies of $\mathcal H$ indexed by $\mathcal T\times\Z^2\times\mathcal I$. There is a map $K\mapsto\widehat K$ from kernels to $\mathcal M$ that preserves linear combinations, products and adjoints and commutes with complex conjugation. If $K$ takes values in finitely many coordinates $F$, then $\widehat K$ is trace class and $\tr(\widehat K)=\tr(K)$.
\end{proposition}

\begin{proof}
For $p\in F_0$ and $\xi\in\mathcal E$ define the slice $\xi_p(t,g)=\xi_{(t,m(q))}(\iota(q),-g_G)$, where $q=p-\pi g$. Up to null sets this identifies $\mathcal E$ with $L^2(F_0;\ell^2(\mathcal T\times\Lam;\mathcal F))$. By equivariance the entry from $(t',g+h)$ to $(t,g)$ is $K_q((t,0),(t',h))$. The source site is stored in the copy $(t',m(q)+m(\bar q-\pi h))$ at $((-h_G)\cdot\iota(q),-g_G-h_G)$. Splitting according to $t,t',h$, the index $m(q)$ and the shift $m(\bar q-\pi h)$, of which only finitely many occur, we obtain a finite sum of operators of the form $\xi\mapsto B\,u_{h_G}\xi$ between two copies, where $B$ is a locally constant field of operators on $\mathcal F$ over $X$. Restricted to one basis vector of $\mathcal F$, such an operator is a finite sum of elements of $\mathcal A$ tensored with fixed vectors of $\mathcal F$, hence lies in $\mathcal K$. Thus $\widehat K\in\mathcal M$. The algebraic laws hold because $\widehat K$ acts on almost every slice by $K_p$.

If $K$ takes values in finitely many coordinates, $\widehat K$ is supported on finitely many copies of $\mathcal H$. The vector $\Omega$ in copy $(t,m,i)$ has slices supported at the site $(t,-[m])$, so its contribution to the trace is the integral of the diagonal coefficient over $F_0+\pi[m]$. Summing over $m$ gives the integral over $\R^2$. See \lean{Oper/\allowbreak{}Transfer}.
\end{proof}

\section{The de Rham complex of a surface family}\label{sec:derham}

To obtain a local and equivariant complex structure on one-forms, we use infinite-dimensional Sobolev spaces on a mesh of squares. We then compare the resulting de Rham complex with a \v{C}ech complex of finite type. Throughout this section $S$ is a fixed surface family. Most constructions are made on one rotation system $S_p$ at a time.

\subsection{Mesh and cover}

Attach to each dart $d$ a $4\times4$ block of unit squares $(d,i,j)$, $0\le i,j\le3$, with coordinates in $[0,4]^2$. The corner $(0,0)$ represents the initial vertex of $d$, $(4,0)$ the midpoint of its edge, $(4,4)$ the centre of its face and $(0,4)$ the midpoint of the previous edge. Glue the bottom side of the block of $d$ to the left side of the block of $\sigma(d)$, and the right side of the block of $d$ to the top side of the block of $\nu(d)$, matching coordinates. Every gluing of squares then joins a bottom or right side to a top or left side and preserves the parameter along the side, so all squares are oriented compatibly.

Three families of \emph{patches} cover the mesh.
\begin{itemize}
\item The patch $N_v$ of a vertex $v$ consists of the squares with $i,j<3$ in the blocks of the darts leaving $v$.
\item The patch $F_f$ of a face $f$ consists of the squares with $i,j\ge1$ in the blocks of the darts of $f$.
\item The patch $E_e$ of an edge $e=\{d,\iota_0d\}$ consists of the squares with $i\ge2$, $j<2$ in the blocks of $d$ and $\iota_0d$ and the squares with $j\ge2$, $i<2$ in the blocks of $\nu d$ and $\nu\iota_0d$.
\end{itemize}
The patches $N_v$ and $F_f$ are unions of $\deg v$ or $\deg f$ sectors of $3\times3$ squares around a common corner, and $E_e$ is a $4\times4$ grid. The two regions of a block belonging to edge patches are disjoint, so each square lies in at most one patch of each family, even in the presence of loops or vertices of degree one.

We take as the \emph{intersections} the following pieces, one of each kind for every dart $d$:
\begin{itemize}
\item $NE_d$: the squares of $N_{v(d)}$ in the block of $d$ with $i=2$ and in the block of $\sigma d$ with $j=2$;
\item $EF_d$: the squares of $F_{f(d)}$ in the block of $d$ with $j=1$ and in the block of $\nu d$ with $i=1$;
\item $NF_d$: the $2\times2$ squares of the block of $d$ in both $N_{v(d)}$ and $F_{f(d)}$;
\item the single squares $(d,2,1)$ and $(d,1,2)$, which lie in one patch of each family.
\end{itemize}
Each pairwise intersection has four squares. The square $(d,2,1)$ lies in $NE_d$, $EF_d$ and $NF_d$, and $(d,1,2)$ lies in $NE_{\sigma^{-1}d}$, $EF_{\nu^{-1}d}$ and $NF_d$. When a vertex or face has degree one, two patches meet in several of these pieces, which we keep separate.

\begin{lemma}\label{lem:share}
Give each patch and each intersection weight $1$ and distribute it evenly over its squares. The alternating sum of the weights carried by the block of $d$, with sign $+$ for patches and triple intersections and $-$ for pairwise ones, is $1/\deg v(d)+1/\deg f(d)-1/2$.
\end{lemma}

\begin{proof}
The block carries $1/\deg v(d)+1/2+1/\deg f(d)$ from the patches, $3$ from the pairwise intersections and $2$ from the triple ones.
\end{proof}

Assign each grid point $(x,y)\in\{0,\dots,4\}^2$ of a block to the vertex family if $\max(x,y)\le2$, to the edge family if otherwise $\min(x,y)\le1$, and to the face family in the remaining cases. This assignment is compatible with the gluings. The \emph{cutoff} $\psi_U$ of a patch $U$ is the sum of the bilinear hat functions of the grid points of $U$ assigned to its family. No grid point on the boundary of $U$ is assigned to its family, so $\psi_U$ vanishes on $\partial U$, and the cutoffs of all patches sum to one.

\subsection{Sobolev spaces on a square}

On the unit square $\square=[0,1]^2$ let $H^1(\square)$ be the closed subspace of $L^2(\square)^3$ of triples $(u,\partial_xu,\partial_yu)$ in which the last two components are weak derivatives of the first, tested against products $\alpha(x)\beta(y)$ where the factor in the direction of differentiation is absolutely continuous with bounded derivative and vanishes at $0$ and $1$, and the other factor is bounded and measurable. Let $J(w_1,w_2)=(-w_2,w_1)$ on $L^2(\square)^2$, so that for real functions $\inner{\nabla g}{J\nabla f}=\int_\square df\wedge dg$. Inner products are linear in the second variable.

Let $E_x$ be averaging in $x$ and $V_x$ the primitive in $x$ with zero mean in $x$, and define $E_y,V_y$ likewise. These operators have norm at most one. If $\partial_xu$ is a weak derivative then $u=E_xu+V_x\partial_xu$. The trace on the side $x=1$ is $E_x(u+x\,\partial_xu)$ and on $x=0$ it is $E_x(u-(1-x)\partial_xu)$, and similarly in $y$; integration by parts against general products holds with these traces. Multiplication by a product of absolutely continuous functions with bounded derivatives preserves $H^1(\square)$ and acts on traces in the expected way. Writing $\bar u=\int_\square u$, we have
\begin{equation*}
u-\bar u=V_x\partial_xu+V_yE_x\partial_yu,
\end{equation*}
so $\norm{u-\bar u}\le\norm{\partial_xu}+\norm{\partial_yu}$, and the mean of each trace differs from $\bar u$ by at most the same amount. If $(w_1,w_2)$ is weakly closed, the same formula with $w_1,w_2$ in place of the derivatives gives a primitive. Finally, for $g=\alpha(x)\beta(y)$ integration by parts expresses $\inner{\nabla g}{J\nabla f}$ as a signed sum over the four sides of the trace of $f$ integrated against the tangential derivative of $g$. See \lean{Sobolev/\allowbreak{}Prof}, \lean{Sobolev/\allowbreak{}Sq}, \lean{Sobolev/\allowbreak{}Volt}, \lean{Sobolev/\allowbreak{}Weak} and \lean{Sobolev/\allowbreak{}H1}.

\subsection{Exactness on patches}

For a finite set $U$ of squares let $H^1(U)\subset\bigoplus_{c\in U}H^1(\square)$ be the closed subspace of families whose traces agree across sides interior to $U$, and $H^1_0(U)$ the subspace of those whose traces also vanish on the boundary of $U$. Put $L^2(U)^2=\bigoplus_{c\in U}L^2(\square)^2$.

\begin{lemma}\label{lem:exact}
Let $U$ be any patch or intersection of the cover.
\begin{enumerate}
\item If $f\in H^1(U)$ and $g\in H^1_0(U)$, then $\inner{\nabla g}{J\nabla f}=0$.
\item If $f\in H^1(U)$ and $\nabla f=0$, then $f$ is constant.
\item If $w\in L^2(U)^2$ and $\inner{\nabla g}{Jw}=0$ for all $g\in H^1_0(U)$, then $w=\nabla f$ for some $f\in H^1(U)$.
\item There is $C$ with $\norm g\le C\norm{\nabla g}$ for all $g\in H^1_0(U)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The combinatorial input is that the dual graph of $U$ is connected and meets the boundary, and that every assignment of numbers $\kappa$ to the oriented interior sides, antisymmetric under reversal and with vanishing circulation around each interior grid point, is of the form $\kappa(c\to c')=z_c-z_{c'}$. The last property is certified for each shape of $U$ by a spanning tree of the dual graph along which $z$ is defined, together with an ordering of the remaining interior sides in which each is forced by the circulation around some interior grid point. See \lean{Sobolev/\allowbreak{}Good}, \lean{Shared/\allowbreak{}Peel} and \lean{Shared/\allowbreak{}Patches}.

(ii) The function $f$ is constant on each square, and the constants agree across interior sides.

(iv) The mean of $g$ on a square differs from the mean of any of its traces by at most a multiple of $\norm{\nabla g}$. Propagating from a boundary side along the dual graph bounds all means, and the inequality on single squares finishes the proof.

(iii) Testing inside one square gives a primitive $f_c$ on each square $c$. For an interior side shared by $c$ and $c'$ and a profile $\alpha$ vanishing at the endpoints, take the test function equal to $\alpha$ along the side and decaying linearly across both squares. Stokes' formula shows that the jump of the traces annihilates $\alpha'$, so the jump is a constant $\kappa(c\to c')$. Testing against the bilinear interpolant of values $z$ at the interior grid points shows that the circulations of $\kappa$ vanish. Correcting each $f_c$ by the constant supplied by the combinatorial input gives $f\in H^1(U)$. See \lean{Sobolev/\allowbreak{}Patch}.

(i) Approximate $f$ by piecewise bilinear interpolants $f_n$ on grids with $n=(m+2)!$ intervals per side. Interior node values are averages of $f$ over an adjacent grid box, node values on a side are averages of the trace over an adjacent interval, and corners identified by the gluing receive one common value. Thus the traces of $f_n$ agree across interior sides. Since $\inner{\nabla g}{J\nabla f_n}$ is minus the conjugate of $\inner{\nabla f_n}{J\nabla g}$ and $f_n$ is a sum of products, Stokes' formula expresses the pairing as a sum over the sides of all squares of the trace of $g$ integrated against the tangential derivative of $f_n$. These terms cancel across interior sides and vanish on $\partial U$, so the identity holds for $f_n$. The gradients $\nabla f_n$ are bounded in $L^2$ uniformly in $n$, and the integral of $\nabla f_n-\nabla f$ over any rectangle $[0,a]\times[0,b]$ spanned by grid lines is $O(n^{-1/2})$. Since every such rectangle with rational $a,b$ is eventually of this form, and the indicators of these rectangles span a dense subspace of $L^2(\square)$, $\nabla f_n$ converges weakly to $\nabla f$ and the identity passes to the limit. The estimates are in \lean{Sobolev/\allowbreak{}Gram}, \lean{Sobolev/\allowbreak{}Grid}, \lean{Sobolev/\allowbreak{}Interp}, \lean{Sobolev/\allowbreak{}Nodes}, \lean{Sobolev/\allowbreak{}Conv} and \lean{Sobolev/\allowbreak{}Green}.
\end{proof}

Let $P_U$ and $P^0_U$ be the orthogonal projections onto $H^1(U)$ and $H^1_0(U)$. Identifying $H^1_0(U)^*$ with $H^1_0(U)$, the complex of $U$ is
\begin{equation*}
H^1(U)\xrightarrow{\ d_0=\nabla\ }L^2(U)^2\xrightarrow{\ d_1=P^0_U\nabla^*J\ }H^1_0(U).
\end{equation*}

\begin{lemma}\label{lem:contr}
For each patch or intersection $U$ of the cover there are a functional $\mathrm{av}_U$ with $\mathrm{av}_U(\mathbf 1)=1$ and bounded operators $h_0,h_1$ such that
\begin{equation*}
\mathrm{av}_U(f)\mathbf 1+h_0d_0f=f,\qquad d_0h_0+h_1d_1=1,\qquad d_1h_1=1
\end{equation*}
on the three terms of the complex. These operators and the projections $P_U,P^0_U$ are natural under isomorphisms of patches, and $P_U$ is real.
\end{lemma}

\begin{proof}
Let $\mathrm{av}_U(f)=\inner{\mathbf 1}{f}/\inner{\mathbf 1}{\mathbf 1}$. By Lemma~\ref{lem:exact}, $L^2(U)^2$ is the orthogonal sum of $\nabla H^1(U)$ and the closed subspace $J^*\nabla H^1_0(U)$. Let $h_0$ send the first component to its unique primitive orthogonal to $\mathbf 1$ and kill the second, and let $h_1$ be the right inverse of $d_1$ with values in the second component. Boundedness follows from the open mapping theorem. Each operator is characterized by a least-squares condition, which gives naturality, and reality of $P_U$. See \lean{Shared/\allowbreak{}Ginv}, \lean{Shared/\allowbreak{}LocSpec}, \lean{Shared/\allowbreak{}LocBuild} and \lean{Shared/\allowbreak{}LocFam}.
\end{proof}

\subsection{The double complex}

We now assemble kernels. The sites are indexed by a dart, a square of its block and one of three slots. In the global layer only one slot is used. In layer $0$ the slots hold the patches of the three families containing the square, in layer $1$ the three kinds of pairwise intersection, and in layer $2$ the triple intersection. Thus every cochain is stored on the squares themselves, and restriction maps act inside single squares. All spaces below are ranges of idempotent kernels, regarded as separate spaces. To fit functions and vector fields into one fibre $\mathcal F=\ell^2(\mathbb N)$ we fix isometric identifications respecting complex conjugation (\lean{Sobolev/\allowbreak{}RealIso}, \lean{Sobolev/\allowbreak{}Trans}).

\runin{The global complex.} For a family $f$ of elements of $H^1(\square)$ over all squares put
\begin{equation*}
qf=\sum_U\psi_U\,P_U(f|_U),
\end{equation*}
summed over the patches of the three families. Each summand lies in $H^1_0(U)$, so the restriction of $qf$ to each patch $V$ lies in $H^1(V)$ and is fixed by $P_V$. Since the cutoffs sum to one, $q$ is an idempotent. Let $A=\nabla q$ and let $W$ be the space of all $L^2$ vector fields. For $f$ supported at one square, $qf$ is a finite sum of elements of spaces $H^1_0(U)$, and Lemma~\ref{lem:exact}(i) gives $\inner{Af}{JAg}=0$. Thus $A^*JA=0$ and we have the complex
\begin{equation*}
K_\bullet\colon\quad \operatorname{ran}q\xrightarrow{\ A\ }W\xrightarrow{\ A^*J\ }\operatorname{ran}q^*.
\end{equation*}

\runin{The double complex.} For $i,l\in\{0,1,2\}$ let $B_{i,l}$ be the direct sum, over the patches ($i=0$) or intersections ($i=1,2$), of the $l$-th term of their complexes, with vertical differentials $d_0,d_1$. Order the families as vertex, edge, face. In degrees $l=0,1$ the horizontal maps are restriction $K_l\to B_{0,l}$ and the usual \v{C}ech differentials, with signs $E-N$, $F-E$, $F-N$ and $EF-NF+NE$. They are contracted by the standard homotopy $(hc)(\tau)=\sum_U\psi_Uc(U\tau)$, where each term is multiplied by the cutoff of the inserted family $U$. In degree $l=2$ we instead build the homological row running from the triple intersections down to $\operatorname{ran}q$ by signed extension by zero, with the transposed homotopy, again given by multiplication by cutoffs, and then take adjoints of all maps. The resulting horizontal maps commute with $d_1$ because extension by zero commutes with $\nabla$. Each augmented row $K_l\to B_{0,l}\to B_{1,l}\to B_{2,l}$ is therefore contractible.

\runin{The complex of constants.} Let $C_i$ have one complex coordinate for each patch or intersection of layer $i$. Concretely, $C_i$ is the range of the projection that averages one fixed coordinate of $\mathcal F$ over the squares of each such piece. The horizontal \v{C}ech differentials induce differentials on $C_\bullet$. The inclusion of constants $C_i\to B_{i,0}$ is a chain map, and the operators of Lemma~\ref{lem:contr} contract each column $B_{i,\bullet}$ onto $C_i$.

\begin{proposition}\label{prop:datum}
The constructions above define kernels forming a complex $K_\bullet$ with $A^*JA=0$, where $J$ is a skew-adjoint complex structure on $W$ and $q$, $A$, $J$ and the orthogonal projection onto $W$ are real, a $3\times3$ double complex $B_{\bullet,\bullet}$ whose augmented rows are contractible and whose columns contract onto a complex $C_\bullet$ whose spaces are given by idempotents with values in finitely many coordinates, with
\begin{equation*}
\tr(C_0)-\tr(C_1)+\tr(C_2)=\chi(S).
\end{equation*}
\end{proposition}

\begin{proof}
All identities are verified on each rotation system separately. Every entry at a dart depends only on the rotation system within a bounded distance, determined by the bound on degrees, so entries are local in $p$ and have finite propagation. Naturality in Lemma~\ref{lem:contr} gives equivariance. The diagonal coefficient of the averaging projection defining $C_i$ at each square of a piece with $k$ squares is $1/k$, and Lemma~\ref{lem:share} gives the formula for the trace. The bookkeeping occupies \lean{Arith/\allowbreak{}DatComb}, \lean{Arith/\allowbreak{}DatCell}, \lean{Arith/\allowbreak{}DatSem}, \lean{Arith/\allowbreak{}DatSurf}, \lean{Arith/\allowbreak{}DatNav}, \lean{Arith/\allowbreak{}DatKer}, \lean{Arith/\allowbreak{}DatOp}, \lean{Arith/\allowbreak{}DatMain} and \lean{Arith/\allowbreak{}DatTrace}.
\end{proof}

\section{Conclusion of the proof}\label{sec:proof}

\begin{lemma}\label{lem:zigzag}
Let $K_\bullet$, $B_{\bullet,\bullet}$ and $C_\bullet$ be given by operators in $\mathcal M$ satisfying the identities of Proposition~\ref{prop:datum} for the complexes, the contractions of the augmented rows and the contractions of the columns. There is a homotopy equivalence $C_\bullet\to K_\bullet$ whose forward components lie in $\mathcal M$.
\end{lemma}

\begin{proof}
Place the spaces in separate summands and give the total complex $\operatorname{Tot}B$ the differential formed from the horizontal and vertical differentials with the usual signs. Both $K_\bullet$ and $C_\bullet$ map into $\operatorname{Tot}B$.

Consider the mapping cone of either map, with differential $\Delta_1+\Delta_2$, where $\Delta_1$ runs in the contracted direction and $\Delta_2$ across it. Let $H$ be the contraction of $\Delta_1$. The defect $N=1-(\Delta_1+\Delta_2)H-H(\Delta_1+\Delta_2)=-(\Delta_2H+H\Delta_2)$ moves one step back in the contracted direction, so $N^4=0$. As $N$ commutes with $\Delta_1+\Delta_2$, the operator $H(1+N+N^2+N^3)$ contracts the cone. The blocks of a contraction of a mapping cone provide a homotopy inverse of the map. Composing the map $C_\bullet\to\operatorname{Tot}B$ with the inverse of $K_\bullet\to\operatorname{Tot}B$ gives the homotopy equivalence. The forward components of this equivalence are polynomials in the given operators. See \lean{Oper/\allowbreak{}Perturb}, \lean{Oper/\allowbreak{}Grid}, \lean{Oper/\allowbreak{}Dbl} and \lean{Oper/\allowbreak{}Zig}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:half}]
Apply Proposition~\ref{prop:transfer} to the kernels of Proposition~\ref{prop:datum}, keeping the same notation. The idempotents defining the spaces $C_i$ are trace class with alternating trace $\chi(S)$. Replace them by the orthogonal projections onto their ranges, which have the same traces.

Let $P$ be the orthogonal projection onto the range of $q^*$, which is the orthogonal complement of $\ker q$. It lies in $\mathcal M$ by the Kaplansky formula and is real. We have $Pq=P$ and $qP=q$, so $AP=A$ and $A^*J$ takes values in $P$. Replacing both outer terms of $K_\bullet$ by $P$ and composing the maps to and from $B_{0,\bullet}$ with the isomorphisms induced by $P$ and $q$ preserves all identities. We obtain the complex $P\xrightarrow{A}W\xrightarrow{A^*J}P$.

By Lemma~\ref{lem:zigzag} there is a homotopy equivalence from $C_\bullet$ to this complex, and its mapping cone is exact. Lemma~\ref{lem:cone} shows that the folded operator
\begin{equation*}
D\colon P\oplus P\to W,\qquad D(f,g)=Af-JAg,
\end{equation*}
is Fredholm with $\ind(D)=\chi(S)$; here $(A^*J)^*=-JA$. The complex structure $J_0(f,g)=(g,-f)$ on $P\oplus P$ satisfies
\begin{equation*}
DJ_0(f,g)=Ag+JAf=JD(f,g).
\end{equation*}
All data are real, so Lemma~\ref{lem:halving} gives a Fredholm operator of index $\chi(S)/2$, and Proposition~\ref{prop:indtrace} concludes. See \lean{Oper/\allowbreak{}Half} and \lean{Oper/\allowbreak{}DatumIdx}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take $n=10$ and the system $(X,G,\mu)$ of Section~\ref{sec:torus}, which satisfies the hypotheses by Proposition~\ref{prop:system}. Proposition~\ref{prop:vanish} provides a surface family $S$ with $\chi(S)\in\Delta$ and $\varphi(\chi(S))$ odd. By Theorem~\ref{thm:half}, $\chi(S)/2\in\tau_\mu(K_0(C(X)\rtimes G))$. By Corollary~\ref{cor:half} this number lies outside $\Gamma$, hence outside $\freq$. Since $\freq$ is contained in $\tau_\mu(K_0(C(X)\rtimes G))$ (\lean{frequencyModule\_\allowbreak{}le\_\allowbreak{}traceRange}), the inclusion is strict.
\end{proof}

\appendix
\section{Weights of the cycle}\label{app:weights}

Table~\ref{tab:weights} lists the integers $W_i(j_1,j_2,j_3)$ used in the proof of Proposition~\ref{prop:vanish}. They are stored in \lean{Arith/\allowbreak{}CobCycle}.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{c*{7}{r}@{\hspace{8pt}}c*{7}{r}}
\toprule
$(j_1,j_2,j_3)$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & $(j_1,j_2,j_3)$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 \\
\midrule
$(0,1,2)$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $(1,2,3)$ & $-26$ & $-4$ & $-1$ & $3$ & $-28$ & $5$ & $30$ \\
$(0,1,3)$ & $-23$ & $4$ & $-33$ & $-24$ & $14$ & $-15$ & $74$ & $(1,2,4)$ & $14$ & $-22$ & $-8$ & $20$ & $-38$ & $57$ & $-18$ \\
$(0,1,4)$ & $22$ & $-24$ & $21$ & $-35$ & $7$ & $32$ & $-23$ & $(1,2,5)$ & $-8$ & $12$ & $-6$ & $18$ & $-21$ & $-23$ & $21$ \\
$(0,1,5)$ & $-7$ & $17$ & $10$ & $28$ & $-13$ & $-20$ & $-20$ & $(1,3,4)$ & $31$ & $3$ & $-10$ & $-17$ & $5$ & $15$ & $-21$ \\
$(0,2,3)$ & $-3$ & $2$ & $55$ & $-10$ & $-18$ & $-28$ & $-28$ & $(1,3,5)$ & $-18$ & $-3$ & $8$ & $8$ & $-2$ & $-19$ & $-4$ \\
$(0,2,4)$ & $-33$ & $13$ & $9$ & $31$ & $-41$ & $-15$ & $10$ & $(1,4,5)$ & $1$ & $-2$ & $7$ & $-6$ & $18$ & $-6$ & $-32$ \\
$(0,2,5)$ & $17$ & $-14$ & $-40$ & $-7$ & $4$ & $37$ & $26$ & $(2,3,4)$ & $-13$ & $-6$ & $9$ & $19$ & $-5$ & $-11$ & $-15$ \\
$(0,3,4)$ & $-4$ & $13$ & $-18$ & $-21$ & $17$ & $7$ & $46$ & $(2,3,5)$ & $2$ & $8$ & $-10$ & $-16$ & $32$ & $9$ & $3$ \\
$(0,3,5)$ & $13$ & $3$ & $10$ & $-28$ & $9$ & $7$ & $-25$ & $(2,4,5)$ & $-16$ & $8$ & $10$ & $-27$ & $36$ & $1$ & $-1$ \\
$(0,4,5)$ & $-5$ & $3$ & $-1$ & $-11$ & $3$ & $-8$ & $11$ & $(3,4,5)$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ \\
\bottomrule
\end{tabular}
\caption{The weights $W_i(j_1,j_2,j_3)$. The numbered columns correspond to the families $i=1,\dots,7$.}\label{tab:weights}
\end{table}

\section{Correspondence with the Lean formalization}\label{app:lean}

\subsection{Code and verification}

The full Lean formalization is available at the commit cited in~\cite{Repo}. It uses Lean v4.36.0 and Mathlib at commit \texttt{fc4f59e577feb1a49566\allowbreak{}71bc04ac18aaaf8cd842}, and consists of 32,050 lines. Apart from Mathlib and its dependencies it uses no outside code. The file \lean{Challenge.\allowbreak{}lean} contains the definitions and the statement of Theorem~\ref{thm:main} and imports only Mathlib. Because the development is large, only this file accompanies the paper as an ancillary file. The proof is in \lean{Solution.\allowbreak{}lean} and in the modules under \lean{GapLabelling} at the cited commit.

The verification script supplied with the code confirms that all dependencies are at their pinned commits, builds the project, and runs \lean{lake comparator}. This tool checks that the proof establishes the stated theorem and depends on no axioms other than \lean{propext}, \lean{Quot.\allowbreak{}sound} and \lean{Classical.\allowbreak{}choice}. In the default mode of the script, which was used on 1 January 2027, the proof is replayed through Lean's kernel and through the independent kernel \lean{con-ron}. The module \lean{Sanity} contains further checks on the definitions. It is built with the project and lies outside the comparison. The ancillary script \lean{check\_\allowbreak{}certificates.\allowbreak{}py} repeats the finite computations of Lemma~\ref{lem:cert} and Proposition~\ref{prop:vanish}.

\subsection{Encoding of the crossed product and the trace}\label{app:enc}

The definitions \lean{IsCantorSet}, \lean{IsFreeAction} and \lean{IsMinimalAction} are those given after Theorem~\ref{thm:main} and follow~\cite[Section~1]{KP}. The action is required to be continuous, and $\mu$ is a probability measure on the Borel $\sigma$-algebra that every translation preserves. The group \lean{frequencyModule} is generated by the integrals of continuous integer-valued functions. On a compact space with a finite measure it consists exactly of these integrals (\lean{Sanity.\allowbreak{}mem\_\allowbreak{}frequencyModule}). Kaminker and Putnam identify it with $\mu(K_0(C(X)))$~\cite[Section~1]{KP}.

\runin{The crossed product.} Lean works on the Hilbert space $L^2(X\times\Z^n)$ for the product of $\mu$ and counting measure. The algebra \lean{crossedProduct} is the norm closure of the unital $*$-algebra generated by the operators of multiplication by functions $f\in C(X)$ and the translations $(u_h\xi)(x,g)=\xi((-h)\cdot x,g-h)$. These operators are specified by relations, and \lean{Sanity.\allowbreak{}existsUnique\_\allowbreak{}multiplication} and \lean{Sanity.\allowbreak{}existsUnique\_\allowbreak{}translation} show that each exists and is unique. Benameur and Mathai define their (twisted) crossed product in the same way, as the norm completion of the compactly supported continuous functions acting by the left regular representation on $L^2(X,\mu)\otimes\ell^2(\Z^n)$~\cite[Section~3.1]{BM}. Benameur and Oyono-Oyono work with the reduced crossed product~\cite[Section~1.2]{BOO07}. Matui formulates the question for the reduced groupoid C*-algebra and notes that for transformation groupoids of $\Z^n$ this recovers the classical formulation~\cite[Section~1.2]{M}. For amenable groupoids the distinction between the full and the reduced algebra is immaterial~\cite[Section~3]{PY}. An invariant probability measure of a minimal action charges every nonempty open set (\lean{Sanity.\allowbreak{}full\_\allowbreak{}support}), and in the case of one homeomorphism Bellissard observes that this makes the induced trace faithful~\cite[Section~6.4]{B92}.

\runin{The trace.} Let $\Omega$ be the vector equal to $1$ on $X\times\{0\}$ and to $0$ elsewhere. The functional \lean{trace} is $T\mapsto\operatorname{Re}\inner{\Omega}{T\Omega}$. It sends $fu_0$ to $\operatorname{Re}\int f\,d\mu$ and $fu_h$ to $0$ for $h\ne0$ (\lean{ctrace\_\allowbreak{}mono}), in agreement with~\cite[Section~3.1, (4)]{BM} and~\cite[Section~1.1]{BOO07}, and it is tracial on \lean{crossedProduct} (\lean{Oper.\allowbreak{}trace\_\allowbreak{}comm}).

\runin{The range of the trace on $K_0$.} Lean does not define $K_0$ as a group. The group \lean{traceRange} is the subgroup of $\R$ generated by the numbers $\sum_i\tm(p_{ii})$, where $p$ runs over the self-adjoint projections in matrix algebras over \lean{crossedProduct}. In~\cite[Section~1.1]{BOO07} the induced homomorphism on $K_0$ is defined on differences $[e]-[e']$ of classes of such projections by $\sum_i\tm(e_{ii})-\sum_i\tm(e'_{ii})$. The lemma \lean{Sanity.\allowbreak{}range\_\allowbreak{}eq\_\allowbreak{}closure} records that the image of a homomorphism to $\R$ out of a group whose elements are differences of generators is the subgroup generated by the values on the generators.

The agreement of these three encodings with the usual crossed product, its trace and the image of the trace on $K_0$ lies outside the formal proof. It rests on the sources just cited. Subject to this agreement, \lean{Sanity.\allowbreak{}not\_\allowbreak{}conjecture} derives the negation of the universal statement of~\cite[Conjecture~1.1]{KP} from Theorem~\ref{thm:main}.

\subsection{Table of correspondences}

Table~\ref{tab:lean} lists, for each numbered statement, the Lean declarations that express or prove it. The declarations lie in the namespace \lean{GapLabelling} or in one of its subnamespaces \lean{Shared}, \lean{Arith}, \lean{Arith.\allowbreak{}CobAlg}, \lean{Arith.\allowbreak{}Dat}, \lean{Oper}, \lean{Oper.\allowbreak{}Frame}, \lean{Oper.\allowbreak{}Pert} and \lean{Sobolev}. All files except \lean{Solution.\allowbreak{}lean} lie under the directory \lean{GapLabelling}. The ancillary file \lean{correspondence.\allowbreak{}csv} gives full names and line numbers and also covers unnumbered definitions. In that file, \emph{direct} means that the declaration states the same fact, \emph{weakening} that the paper states less than the declaration, \emph{composition} that the fact follows from the listed declarations by elementary steps, and \emph{cited} that a statement of context rests on the literature.

{\small
\begin{longtable}{@{}l>{\raggedright\arraybackslash}p{0.52\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}@{}}
\caption{Numbered statements and the corresponding Lean declarations.}\label{tab:lean}\\
\toprule
Paper & Lean declarations & Files \\
\midrule
\endfirsthead
\toprule
Paper & Lean declarations & Files \\
\midrule
\endhead
\bottomrule
\endfoot
Theorem~\ref{thm:main} & \lean{exists\_\allowbreak{}counterexample}, \lean{counterexample\_\allowbreak{}of} & Solution, Join \\
Definition~\ref{def:cut} & \lean{IsCut}, \lean{areaGroup} & Shared/\allowbreak{}Basic \\
Lemma~\ref{lem:simple} & \lean{simple\_\allowbreak{}off}, \lean{Simple} & Arith/\allowbreak{}Gamma, Arith/\allowbreak{}Flow \\
Proposition~\ref{prop:system} & \lean{isCantorSet}, \lean{isFreeAction}, \lean{isMinimalAction}, \lean{measurePreserving\_\allowbreak{}move}, \lean{frequencyModule\_\allowbreak{}le\_\allowbreak{}areaGroup}, \lean{counterexample\_\allowbreak{}of} & Oper/\allowbreak{}Space, Join \\
Proposition~\ref{prop:gamma} & \lean{Delta}, \lean{Arith.\allowbreak{}phi}, \lean{areaGroup\_\allowbreak{}le}, \lean{holds\_\allowbreak{}emb}, \lean{Arith.\allowbreak{}NN}, \lean{gammaBound} & Arith/\allowbreak{}Gamma, Arith/\allowbreak{}Cert \\
Corollary~\ref{cor:half} & \lean{half\_\allowbreak{}not\_\allowbreak{}mem} & Join \\
Lemma~\ref{lem:flow} & \lean{exists\_\allowbreak{}flow}, \lean{IsFlow} & Arith/\allowbreak{}Area \\
\eqref{eq:corner} & \lean{two\_\allowbreak{}pot} & Arith/\allowbreak{}Gamma \\
Lemma~\ref{lem:cert} & \lean{cert\_\allowbreak{}inv}, \lean{cert\_\allowbreak{}resid} & Arith/\allowbreak{}Cert \\
Lemma~\ref{lem:corner} & \lean{ev\_\allowbreak{}csym}, \lean{psi\_\allowbreak{}csym}, \lean{corner}, \lean{corner\_\allowbreak{}parity} & Arith/\allowbreak{}Gamma, Arith/\allowbreak{}Parity \\
Definition~\ref{def:surf} & \lean{Surf}, \lean{Surf.\allowbreak{}euler} & Shared/\allowbreak{}Surf \\
\eqref{eq:basic} & \lean{tcyc\_\allowbreak{}shift}, \lean{tcyc\_\allowbreak{}neg}, \lean{tcyc\_\allowbreak{}exch} & Shared/\allowbreak{}Group \\
Definition~\ref{def:piece} & \lean{Shared.\allowbreak{}Piece} & Shared/\allowbreak{}Piece \\
Lemma~\ref{lem:glue} & \lean{AnyPiece.\allowbreak{}glue} & Shared/\allowbreak{}Glue \\
Lemma~\ref{lem:sound} & \lean{cobe\_\allowbreak{}sound}, \lean{OddSurface} & Shared/\allowbreak{}Group, Shared/\allowbreak{}Surf \\
Lemma~\ref{lem:pants} & \lean{pantsExist}, \lean{Shared.\allowbreak{}cob} & Shared/\allowbreak{}Pants, Shared/\allowbreak{}Group \\
Lemma~\ref{lem:ladder} & \lean{ladderExist}, \lean{Shared.\allowbreak{}cob}, \lean{CobAlg.\allowbreak{}lad} & Sobolev/\allowbreak{}Ladder, Shared/\allowbreak{}Group, Arith/\allowbreak{}CobLaws \\
Lemma~\ref{lem:swap} & \lean{swapExist}, \lean{Shared.\allowbreak{}cob} & Shared/\allowbreak{}Swap, Shared/\allowbreak{}Group \\
Proposition~\ref{prop:cob} & \lean{cobExists}, \lean{Shared.\allowbreak{}Cob} & Shared/\allowbreak{}Exists, Shared/\allowbreak{}Cob \\
Lemma~\ref{lem:expand} & \lean{exists\_\allowbreak{}stepHom}, \lean{T\_\allowbreak{}expand} & Arith/\allowbreak{}CobLaws \\
Lemma~\ref{lem:alt} & \lean{sym\_\allowbreak{}swap}, \lean{T\_\allowbreak{}exch\_\allowbreak{}swap}, \lean{CobAlg.\allowbreak{}tri} & Arith/\allowbreak{}CobExpand \\
Lemma~\ref{lem:rel} & \lean{CobAlg.\allowbreak{}rel}, \lean{sum\_\allowbreak{}tri}, \lean{CobAlg.\allowbreak{}coef}, \lean{CobAlg.\allowbreak{}chi} & Arith/\allowbreak{}CobExpand \\
Proposition~\ref{prop:vanish} & \lean{cobVanishes}, \lean{cobExists}, \lean{total\_\allowbreak{}false}, \lean{total\_\allowbreak{}true}, \lean{totalChi\_\allowbreak{}odd} & Arith/\allowbreak{}CobCycle, Shared/\allowbreak{}Exists \\
Theorem~\ref{thm:half} & \lean{halfEuler\_\allowbreak{}of}, \lean{modelExists\_\allowbreak{}of}, \lean{patchesGood}, \lean{datumExists}, \lean{datumIndex} & Join, Sobolev/\allowbreak{}Green, Shared/\allowbreak{}Patches, Arith/\allowbreak{}DatTrace, Oper/\allowbreak{}DatumIdx \\
Lemma~\ref{lem:projtrace} & \lean{tr\_\allowbreak{}mem\_\allowbreak{}traceRange} & Oper/\allowbreak{}TC \\
Definition~\ref{def:index} & \lean{Frame.\allowbreak{}Fredholm}, \lean{Frame.\allowbreak{}Parametrix}, \lean{Frame.\allowbreak{}ind}, \lean{Frame.\allowbreak{}idx}, \lean{Parametrix.\allowbreak{}ind\_\allowbreak{}eq} & Oper/\allowbreak{}Index \\
Proposition~\ref{prop:indtrace} & \lean{ind\_\allowbreak{}mem\_\allowbreak{}traceRange} & Oper/\allowbreak{}IndexTrace \\
Lemma~\ref{lem:halving} & \lean{halving\_\allowbreak{}of\_\allowbreak{}eq}, \lean{Frame.\allowbreak{}CStr}, \lean{Frame.\allowbreak{}Conj} & Oper/\allowbreak{}Halving \\
Lemma~\ref{lem:cone} & \lean{ind\_\allowbreak{}fold}, \lean{ChainMap3.\allowbreak{}ConeExact}, \lean{Cplx3.\allowbreak{}fold} & Oper/\allowbreak{}Cone \\
Definition~\ref{def:ker} & \lean{Oper.\allowbreak{}Ker} & Oper/\allowbreak{}Kernel \\
Proposition~\ref{prop:transfer} & \lean{Ker.\allowbreak{}op}, \lean{Ker.\allowbreak{}op\_\allowbreak{}add}, \lean{Ker.\allowbreak{}op\_\allowbreak{}smul}, \lean{Ker.\allowbreak{}op\_\allowbreak{}mul}, \lean{Ker.\allowbreak{}op\_\allowbreak{}star}, \lean{op\_\allowbreak{}mem\_\allowbreak{}mult}, \lean{op\_\allowbreak{}cj}, \lean{op\_\allowbreak{}mem\_\allowbreak{}tc}, \lean{tr\_\allowbreak{}op}, \lean{ktr} & Oper/\allowbreak{}Transfer, Shared/\allowbreak{}Datum \\
Lemma~\ref{lem:share} & \lean{share\_\allowbreak{}sum} & Arith/\allowbreak{}DatComb \\
Lemma~\ref{lem:exact} & \lean{green\_\allowbreak{}patch}, \lean{const\_\allowbreak{}patch}, \lean{poinc\_\allowbreak{}patch}, \lean{dirich\_\allowbreak{}patch}, \lean{patchesGood} & Sobolev/\allowbreak{}Green, Sobolev/\allowbreak{}Patch, Shared/\allowbreak{}Patches \\
Lemma~\ref{lem:contr} & \lean{locFamExists}, \lean{LocOps.\allowbreak{}Valid}, \lean{LocFam} & Shared/\allowbreak{}LocFam, Shared/\allowbreak{}Model \\
Proposition~\ref{prop:datum} & \lean{datumExists}, \lean{euler\_\allowbreak{}eq}, \lean{Datum}, \lean{Datum.\allowbreak{}Valid} & Arith/\allowbreak{}DatTrace, Shared/\allowbreak{}Datum \\
Lemma~\ref{lem:zigzag} & \lean{he3}, \lean{HE3}, \lean{Dbl.\allowbreak{}Ok}, \lean{Dbl.\allowbreak{}In} & Oper/\allowbreak{}Zig, Oper/\allowbreak{}Dbl \\
Table~\ref{tab:weights} & \lean{CobAlg.\allowbreak{}wt} & Arith/\allowbreak{}CobCycle \\
\end{longtable}
}

\subsection{Differences between the text and the formal statements}

\runin{The main theorem.} The formal statement asserts the existence of some $n\ge1$. The value $n=10$ occurs only inside the proof, in \lean{counterexample\_\allowbreak{}of}.

\runin{Arithmetic.} Elements of $\O$ are represented by their six integer coordinates, with an explicit multiplication and an embedding into $\R$. The formal symbolic expressions \lean{Sym} index quadratic monomials by ordered pairs and also admit monomials involving $o_0$ or $o_1$, which have value zero. Lemma~\ref{lem:simple} is stated in Lean as the condition that no third line passes through the intersection of two non-parallel lines. The functional \lean{psi} is $2\Phi$. Most of the development uses the relation \lean{Holds} between a real number and an integer in place of $\Delta$ and $\varphi$. The interface \lean{GammaBound} asks only for some odd multiplier in place of $M^2$, and Proposition~\ref{prop:gamma} combines the specific declarations \lean{Delta}, \lean{phi}, \lean{areaGroup\_\allowbreak{}le} and \lean{holds\_\allowbreak{}emb}. Lemma~\ref{lem:flow} is proved for all offsets for which no three lines are concurrent. Lemma~\ref{lem:cert} appears as an explicit factorization of $M$ and as evenness of the coordinates of a difference.

\runin{Surfaces and pieces.} The structure \lean{Surf} stores only the links of the darts $(t,0)$, so equivariance holds by construction. The group $\mathcal C$ is the free abelian group \lean{Cyc} on families of graphs. A formal piece carries the integer $\varphi(\chi(\Pi))$. The proof of Lemma~\ref{lem:glue} shows that the two Euler characteristics are in fact equal. For each of Lemmas~\ref{lem:pants}, \ref{lem:ladder} and~\ref{lem:swap}, Lean first constructs a piece whose boundary is the expected combination or its negative and whose charge has the expected parity, and then derives the relation in \lean{cob}. The interface \lean{Cob} records additivity of $L_{x,y}$, and \lean{lad} packages it as a homomorphism. In \lean{Cob} the function $T$ is defined on all triples, with laws only for path systems.

\runin{Algebra of the cobordism group.} The expansion in \lean{T\_\allowbreak{}expand} is more general than that of Lemma~\ref{lem:expand}: outside $I$ it allows any vector killed by the chosen homomorphism, and inside $I$ any vector of weight zero. The frame is indexed by pairs consisting of a half and an index in $\{0,\dots,5\}$. The symbols $[k,l,m]$ are \lean{tri}, and Lemma~\ref{lem:alt} combines its definition with \lean{sym\_\allowbreak{}swap} and \lean{T\_\allowbreak{}exch\_\allowbreak{}swap}. Lemma~\ref{lem:rel} is stated in \lean{CobAlg.\allowbreak{}rel} with collected coefficients, which \lean{sum\_\allowbreak{}tri} identifies with the triple sum, and $N$ is called \lean{chi}. The family $i$ of Table~\ref{tab:weights} has index $i-1$ in \lean{CobAlg.\allowbreak{}wt}. The second sentence of Proposition~\ref{prop:vanish} combines \lean{cobVanishes} with \lean{cobExists}.

\runin{Index theory.} Theorem~\ref{thm:half} is assembled in \lean{Solution.\allowbreak{}lean} from \lean{halfEuler\_\allowbreak{}of} and its inputs, and holds for arbitrary offsets, as does Proposition~\ref{prop:system}. The results of Section~\ref{sec:index} up to Lemma~\ref{lem:cone} are proved for an arbitrary action of $\Z^n$ and a general frame of orthogonal copies of $\mathcal H$ in a Hilbert space. Lean defines the index through a chosen parametrix whose defects are themselves trace class, and \lean{Parametrix.\allowbreak{}ind\_\allowbreak{}eq} shows that it agrees with Definition~\ref{def:index}. Lemma~\ref{lem:halving} holds for any conjugation compatible with the frame. The structure \lean{Ker} allows an arbitrary inner product space as fibre, and Proposition~\ref{prop:transfer} collects several separate lemmas.

\runin{The de Rham complex.} The four properties in Lemma~\ref{lem:exact} are proved for finite sets of squares satisfying combinatorial conditions (\lean{Sobolev.\allowbreak{}Good}), and \lean{patchesGood} verifies these for the cover. The operators of Lemma~\ref{lem:contr} and the data of Proposition~\ref{prop:datum} are constructed for any model of a square satisfying an abstract interface. In the structure \lean{Datum} the space $W$ is given by an orthogonal projection, and the identities of the double complex are listed in \lean{Datum.\allowbreak{}Valid}. Lemma~\ref{lem:zigzag} is proved in an arbitrary ring with an arbitrary subring in place of $\mathcal M$.

The historical account in Section~\ref{sec:intro}, the comparisons with the literature and Remarks~\ref{rem:hull} and~\ref{rem:cohom} are context and are not used in the proofs.

\section*{Statement on the use of AI}

This work was produced by AI agents in a multi-agent proof search set up by the submitter, who is responsible for its publication. No human mathematical contribution is claimed. Dates below are in US Eastern time.

\emph{Discovery and proof.} Early on 31 December 2026 an agent running on Grok was exploring open problems near the topic of finiteness of C*-algebras. According to its notes and logs, it began by studying the conjecture in dimension four through cup squares of degree-two classes, then examined arrangements of lines of the kind that occur in cut-and-project schemes. Before it found the counterexample, it wrote an earlier, unpublished note on four-dimensional schemes that cites the works of Akkermans, Don, Rosenberg and Schochet~\cite{ADRS}, Forrest, Hunton and Kellendonk~\cite{FHK}, G\"ahler, Hunton and Kellendonk~\cite{GHK}, Kalugin~\cite{K}, Liu, Rosenberg and Trevi\~no~\cite{LRT}, Matui (2026)~\cite{M} and Rosenberg~\cite{R}. The literature screen for that note also lists the works of Benameur and Oyono-Oyono~\cite{BOO}, Kaminker and Putnam~\cite{KP}, Bellissard, Benedetti and Gambaudo~\cite{BBG} and Kellendonk~\cite{Kel}. Computer searches over number fields of higher rank then led to the example, and the agent recorded an informal proof through the Chern character shortly before 5 a.m. that morning. The screen accompanying that proof adds, among others, the works of Benameur and Mathai~\cite{BM} and Matui and Mori~\cite{MM}. The record consists of notes, logs of attempted approaches and screening summaries, and does not show in what order or how fully each work was read. It mentions neither the work of Proietti and Yamashita~\cite{PY}, nor that of Shmalo~\cite{Sh}, nor the homepage on which J.~Liu lists the conjecture as an ongoing project.

\emph{Formalization.} A team of four agents running on Grok formalized the existence of a counterexample in Lean~4 with Mathlib, finishing by 1 January 2027. They kept the arithmetic data and replaced the cohomological route by an explicit functional on areas, a cobordism calculus of equivariant surface families and the halved measured index of a de Rham complex, with the finite certificates checked by the Lean kernel. On 1 January 2027 another agent running on Grok split the proof into modules, renamed namespaces and the theorem, replaced one imported lemma on the countability of Hilbert bases by a self-contained one, gathered checks from the review into a separate module, edited comments, and wrote the documentation of the repository.

\emph{Literature search.} AI agents searched the literature on 31 December 2026 and 1 January 2027: a first screen on 31 December, several reviews, a final check with 226 searches on 1 January, a refresh with 36 queries later that day, and further checks on the afternoon of 1 January covering arXiv, GitHub, Hexagon, Zenodo, other preprint servers, citation lists and the homepages of authors working on the problem. None found an earlier counterexample. Overall the searches covered arXiv, Semantic Scholar citations, zbMATH, DataCite, Zenodo, Hexagon, the Palomar registry, HAL, aiXiv, rStation, MathOverflow, Left to Solve, World Research State, an index of 261 repositories of proofs, and GitHub repositories, issues and code. OpenAlex and Crossref were rate limited during some searches, and for broad keyword queries in the refresh only the top hits were inspected. The works of Bellissard (1986)~\cite{B86}, van Elst~\cite{vE}, Adams~\cite{A}, Moore and Schochet~\cite{MS}, Connes and Moscovici~\cite{CM}, Bellissard and Scoppola~\cite{BS} and Forrest and Hunton~\cite{FH} are cited through later accounts, as indicated in the text. Several journal articles were read as preprints or author manuscripts. Unpublished work cannot be excluded. The homepage of J.~Liu lists the conjecture among his ongoing projects, and an abstract of a talk by M.~Yamashita in September 2026 mentions unspecified applications to it of his work with V.~Proietti.

\emph{Review.} The informal proof was read by AI reviewers and by five AI auditors. For the formalization, separate AI reviewers checked fidelity to the sources and novelty. Five independent AI auditors each examined one of fidelity, vacuity, soundness, generality and style, and all five accepted the proof in its form before packaging, on 1 January 2027. Two further AI agents then checked the repository. No human expert has reviewed this work.

\emph{Writing.} On 1 January 2027 an agent running on Grok wrote this paper from the Lean proof, following its route, and checked the statements against the formalization.

\end{document}